\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={The Einstein volume of three-manifolds: topological floors, global variational bounds, chiral helicity, and the Gauss-map Skyrme bound},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The Einstein volume of three-manifolds: topological floors,
global variational bounds, chiral helicity, and the Gauss-map Skyrme
bound}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Let \((\Sigma, g)\) be a closed oriented Riemannian three-manifold with
Einstein tensor \(G_{ab} = R_{ab} - \tfrac{1}{2} R g_{ab}\), curvature
operator \(M^a{}_b := -g^{ac} G_{cb}\), and Einstein volume
\[J(g) := \int_\Sigma \sqrt{\det(-G_{ab})}\,d^3x = \int_\Sigma \sqrt{\det M}\,dV_g\]
on the open set \(\mathcal U(\Sigma) = \{g : \det M > 0\}\). On a
hypersurface \(\Sigma \subset E^4\) with shape operator \(K\) and Gauss
map \(\nu : \Sigma \to S^3\), the Gauss equation
\(\operatorname{adj} K = M\) identifies \(J(g)\) with the total absolute
Gauss--Kronecker curvature \(\int_\Sigma |\det K|\,dV_g\) and with the
unsigned area swept by \(\nu\). Companion papers {[}MA{]} and {[}MB{]}
established the local realizability operator
\(F = \operatorname{Cod}_g(\tilde K)\), the stationarity of \(J\) at
every realizable metric, the variational maximum \(J \le 2\pi^2\) on
left-invariant metrics on \(S^3\), and the chiral Chern--Simons
difference law.

This paper develops four global pillars of \(J(g)\) and its Gauss-map
realization. First, we complete the off-shell fourth-order variational
calculus of \(J\) on \(\mathcal U(\Sigma)\): an exact curved double-curl
identity for \(\delta G_{ab}(h)\) with a bilinear remainder
\(\Delta^{cd}(M, h)\) orthogonal to
\(\tilde K := \sqrt{\det M}\,M^{-1}\), the explicit fourth-order
Euler--Lagrange gradient
\(\nabla J(g) = -\tfrac{1}{4}\operatorname{Sym}(\operatorname{curl}_g\,{\star}F)\),
its trace law
\(\operatorname{tr}_g(\nabla J) = -\tfrac{1}{4}\operatorname{div}_g(\nabla\tilde H - \operatorname{div}_g\tilde K)\),
and the off-shell Noether--Bianchi identity
\(\operatorname{div}_g(\nabla J) \equiv 0\). Second, for closed oriented
hypersurfaces \(\Sigma^3 = \partial B^4 \subset E^4\), we prove
separated sharp topological floors
\(P(\Sigma) \ge \pi^2(1 + g(\Sigma) + \chi(B))\) and
\(N_-(\Sigma) \ge \pi^2(1 + g(\Sigma) - \chi(B))\) on the positive and
negative curvature totals, the topological sphere gap
\(J(\Sigma) < 4\pi^2 \implies \Sigma \cong S^3\), exact formulas for
three fundamental tubular hypersurfaces, tight saturation for all
surface tubes \(F_h \times S^1\) via Boileau--Zieschang's Heegaard genus
\(g(F_h \times S^1) = 2h + 1\), torsion-cancelling space-curve tubes
linking Fenchel and Fáry--Milnor, pointwise invariance of
\((\det K)_\pm dV\) under parallel normal motion, and two-sided
finite-time focal termination for every \(\Sigma \not\cong S^3\). Third,
we prove the global sharp upper bound \(J(g) \le 2\pi^2\) with an exact
square-deficit identity on all smooth \(O(2)\times O(2)\)-invariant
metrics in \(\mathcal U(S^3)\) (equality holding precisely on the convex
realizable ones), and rule out the indefinite branch \(\mathcal U_-\)
globally in the round conformal class \([\gamma]\) and in the
\(SO(3)\)-symmetric class on \(S^3\). Fourth, we prove the chiral
Chern--Simons sum identity defining the parity-odd chiral helicity
\(H(g) = -\tfrac{1}{2}\int_\Sigma \langle \tilde K, Y\rangle_g\,dV\)
(exact on Berger spheres), relate gravitational Chern--Simons and
Atiyah--Patodi--Singer spectral asymmetry to \(J\) on Milnor metrics and
Hopf Beltrami threading metrics, and show that the Gauss map
\(\nu : \Sigma^3 \to S^3\) is a Skyrme field of degree \(\chi(B)\) whose
quartic Skyrme energy density is the squared intrinsic Einstein norm
\(|G|_g^2\) and whose Manton--Faddeev energy bound
\(\mathcal E_{\kappa_2,\kappa_4}(\nu) \ge 3\sqrt{\kappa_2\kappa_4}\,J(\Sigma) \ge 6\pi^2\sqrt{\kappa_2\kappa_4}\,(1 + g(\Sigma))\)
is saturated exclusively by the round sphere of radius
\(\sqrt{\kappa_4/\kappa_2}\).
\end{abstract}

\emph{This is a companion of {[}MA{]} and {[}MB{]}, which establish the
intrinsic realizability operator \(F(g) = \mathrm{Cod}_g(\tilde K(g))\)
and the global theory of three-dimensional hypersurfaces in Euclidean
four-space \(E^4\). Here the Einstein volume \(J\) is studied globally:
its off-shell variational calculus, its topological floors, its upper
bound on symmetric classes, its chiral Chern--Simons helicity, and the
Gauss map as a Skyrme field.}

\emph{The companion papers {[}MA{]} and {[}MB{]} are deposited at
Zenodo, DOIs
\href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}
and
\href{https://doi.org/10.5281/zenodo.23805266}{10.5281/zenodo.23805266};
the author's earlier archive is under concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
The verification scripts for this paper (\texttt{test\_3001},
\texttt{test\_3002}, \texttt{test\_3003}, \texttt{test\_3025},
\texttt{test\_3037}, \texttt{test\_3040}, \texttt{test\_3044} and
\texttt{test\_668}), together with their run log, are deposited with
this paper at Zenodo under concept DOI
\href{https://doi.org/10.5281/zenodo.25017108}{10.5281/zenodo.25017108}.
Appendix V indexes every displayed result against the script that
reproduces it, and discloses the use of large-language-model systems.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

Let \(\Sigma\) be a closed oriented three-manifold. On the open set
\(\mathcal U(\Sigma) \subset \mathrm{Met}(\Sigma)\) of smooth Riemannian
metrics whose inverted Einstein operator \(M^a{}_b := -g^{ac} G_{cb}\)
(\(G_{ab} = R_{ab} - \tfrac{1}{2} R g_{ab}\)) satisfies \(\det M > 0\),
define the algebraic shape proxy \(\tilde K := \sqrt{\det M}\,M^{-1}\)
and the scale-invariant \textbf{Einstein volume}
\[J(g) := \int_\Sigma \sqrt{\det(-G_{ab})}\,d^3x = \int_\Sigma \sqrt{\det M}\,dV_g.\]
On the open subset \(\mathcal Z(\Sigma) \cap \mathcal U(\Sigma)\) of
metrics realized as smooth non-degenerate hypersurfaces
\(\iota : \Sigma \hookrightarrow E^4\) with shape operator \(K\)
(\(\det K \neq 0\)), the Gauss equation \(\operatorname{adj} K = M\)
yields \(K = \pm \tilde K\) and \(\sqrt{\det M} = |\det K|\), so
\(J(g)\) coincides with the total absolute Gauss--Kronecker curvature
\(\int_\Sigma |\det K|\,dV_g\) and with the unsigned area of the Gauss
map \(\nu : \Sigma \to S^3\). On general closed oriented hypersurfaces
\(\Sigma^3 = \partial B^4 \subset E^4\) (allowing \(\det K\) to vanish
or change sign), \(J(\Sigma) := \int_\Sigma |\det K|\,dV_g\) splits
cleanly into its positive and negative totals
\[P(\Sigma) := \int_{\det K > 0} \det K\,dV_g, \qquad N_-(\Sigma) := \int_{\det K < 0} |\det K|\,dV_g, \qquad J(\Sigma) = P(\Sigma) + N_-(\Sigma).\]

\hypertarget{standing-background-from-companions}{%
\subsubsection{1.1 Standing background from
companions}\label{standing-background-from-companions}}

We build directly on two published companion papers and never re-prove
their theorems:

\begin{itemize}
\tightlist
\item
  \textbf{{[}MA{]}} (Thrussell 2026a, doi:10.5281/zenodo.23765514):
  defines the non-degenerate set
  \(\mathcal U = \mathcal U_+ \sqcup \mathcal U_-\) (where \(M > 0\) on
  \(\mathcal U_+\) and \(M\) has signature \((+, -, -)\) on
  \(\mathcal U_-\)), the third-order realizability operator
  \(F(g) := \operatorname{Cod}_g(\tilde K)\) and its Hodge-dual
  symmetric defect \(Y(g) := {\star}\operatorname{Cod}_g(\tilde K)\),
  proves \(\mathcal Z \cap \mathcal U = \{F(g) = 0\}\) on simply
  connected domains, computes the principal symbol of \(F\), and
  determines its linearisation \(DF_\gamma\) at the unit round sphere
  \((S^3, \gamma)\).
\item
  \textbf{{[}MB{]}} (Thrussell 2026b, doi:10.5281/zenodo.23805266):
  proves that every realizable metric in \(\mathcal U\) is stationary
  for \(J\) ({[}MB, Proposition 5.10 and Theorem 5.19{]}), establishes
  \(J(\Sigma) \ge 2\pi^2\) with equality iff \(\Sigma\) bounds a convex
  body in \(E^4\) ({[}MB, Proposition 5.1{]}), derives the quadratic TT
  Hessian \(J''_\gamma(h, h) \le 0\) at \(\gamma\) ({[}MB, Theorem
  5.5{]}), classifies the compact homogeneous realizations ({[}MB,
  Corollary 4.3{]}), proves \(J(g) \le 2\pi^2\) on left-invariant
  metrics on \(SU(2)\) with equality iff \(g\) is round, with the
  Alexandrov--Fenchel deficit a square ({[}MB, Theorem 5.20, Corollary
  5.20a{]}), shows that no non-round left-invariant metric in
  \(\mathcal U\) is even conformally immersible ({[}MB, Proposition
  5.21{]}), and, in the proof of {[}MB, Proposition 5.10{]}, expresses
  \(J\) through the chiral Chern--Simons difference:
  \(\tfrac{1}{4}[\mathrm{cs}(A_+) - \mathrm{cs}(A_-)] = \det\tilde K\,dV_g\)
  up to an exact form, so
  \(J(g) = \tfrac14\int_{S^3}[\mathrm{cs}(A_+) - \mathrm{cs}(A_-)]\) on
  \(\mathcal U\).
\end{itemize}

Two companion papers treat neighbouring parts of the same geometry and
are cited rather than repeated here:

\begin{itemize}
\tightlist
\item
  \textbf{{[}M8{]}} proves local variational stability
  \(J(g) \le 2\pi^2\) with quantitative \(H^2\) coercivity near
  \(\gamma\) and near every strictly convex realizable metric, Banach
  submanifold charts on \(\mathcal Z\), overdetermined
  Douglis--Nirenberg elliptic estimates on both \(\mathcal U_+\) and
  \(\mathcal U_-\), \(\alpha\)-interpolated cross-curvature flows with
  \(J\)-monotonicity, and the DeWitt supermetric cone laws.
\item
  \textbf{{[}M10{]}} characterizes the scalar-curvature barrier
  \(R \ge 0\) in terms of \(2\)-convexity and TT-ellipticity of \(F\),
  and analyses degenerate and folded hypersurfaces where \(\det K\)
  vanishes along a seam.
\end{itemize}

\hypertarget{what-is-new-in-this-paper}{%
\subsubsection{1.2 What is new in this
paper}\label{what-is-new-in-this-paper}}

The present paper develops four global and variational themes around
\(J(g)\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Off-shell fourth-order variational calculus (§2).} Starting
  from the first variation
  \(\delta(\sqrt{\det M}\,dV_g) = -\tfrac{1}{2}\tilde K^{ab}\delta G_{ab}(h)\,dV_g\),
  Theorem 2.1 establishes the exact curved three-dimensional double-curl
  decomposition of \(\delta G_{ab}(h)\) together with its explicit
  bilinear curvature remainder \(\Delta^{cd}(M, h)\), proves the exact
  pointwise orthogonality \(\tilde K_{cd}\Delta^{cd}(M, h) \equiv 0\),
  extracts the explicit fourth-order Euler--Lagrange gradient
  \(\nabla J(g) = -\tfrac{1}{4}\operatorname{Sym}(\operatorname{curl}_g\,{\star}F(g))\)
  everywhere on \(\mathcal U(\Sigma)\) (not only on \(\mathcal Z\)),
  derives its exact trace law
  \(\operatorname{tr}_g(\nabla J) = -\tfrac{1}{4}\operatorname{div}_g(\nabla\tilde H - \operatorname{div}_g\tilde K)\),
  and confirms the off-shell Noether--Bianchi identity
  \(\operatorname{div}_g(\nabla J) \equiv 0\).
\item
  \textbf{Topological curvature cost, sharp tubes, and parallel motion
  (§3).} Combining Hopf's \emph{curvatura integra} theorem (Hopf 1926),
  Chern--Lashof--Kuiper tight-embedding theory (Chern and Lashof 1957,
  1958; Kuiper 1980; Banchoff and Kühnel 1997; Sharpe 1988), and the
  three-manifold Heegaard-genus Morse bound, Theorem 3.1 separates \(P\)
  and \(N_-\) into the sharp floors
  \(P(\Sigma) \ge \pi^2(1 + g(\Sigma) + \chi(B))\) and
  \(N_-(\Sigma) \ge \pi^2(1 + g(\Sigma) - \chi(B))\) and establishes the
  sphere gap \(J(\Sigma) < 4\pi^2 \implies \Sigma \cong S^3\). Theorems
  3.2--3.4 evaluate \((P, N_-, J)\) directly from explicit \(E^4\)
  embeddings for the three fundamental tubes (\(S^2\times D^2\),
  \(S^1\times D^3\), \(T^2\times D^2\)), general surface tubes
  \(F_h\times S^1\) (saturating Boileau and Zieschang's 1984 Heegaard
  genus \(g(F_h\times S^1) = 2h + 1\) for every tight \(F_h\)), and
  space-curve tubes (where torsion cancels identically, linking Fenchel
  1929 and Fáry 1949 / Milnor 1950 to isotopy-class gaps above
  \(8\pi^2\)). Proposition 3.5 assembles the resulting table of
  \(J_{\min}(\Sigma)\) and embedding obstructions (Hantzsche 1938;
  Rokhlin 1952), and Theorem 3.6 proves pointwise conservation of
  \((\det K)_\pm dV\) under parallel normal motion together with
  two-sided finite-time focal termination for every non-convex
  hypersurface (in particular every \(\Sigma \not\cong S^3\)).
\item
  \textbf{Global upper bounds \(J \le 2\pi^2\) and absence of
  \(\mathcal U_-\) (§4).} Beyond the local convex-neighborhood bounds of
  {[}M8{]} and the homogeneous bound of {[}MB{]}, Theorem 4.1 proves
  \(J(g) \le 2\pi^2\) globally on all smooth cohomogeneity-one
  \(O(2)\times O(2)\)-invariant metrics in \(\mathcal U(S^3)\) via an
  exact square-deficit integral identity whose zero locus is precisely
  the infinite-dimensional family of convex
  \(O(2)\times O(2)\)-realizable hypersurfaces in \(E^4\). Theorem 4.2
  proves globally that the indefinite branch \(\mathcal U_-\) is
  completely disjoint from both the round conformal class \([\gamma]\)
  and the \(SO(3)\)-symmetric class on \(S^3\) (contrasting sharply with
  the Yamabe functional, which is minimized at \(\gamma\)). Proposition
  4.3 collects the left-invariant case from {[}MB, Theorem 5.20,
  Corollary 5.20a{]} in the notation used here.
\item
  \textbf{Chiral Chern--Simons helicity, APS spectral asymmetry, and the
  Gauss-map Skyrme bound (§§5--6).} Theorem 5.1 pairs the difference law
  of {[}MB, Proposition 5.10{]} with the exact chiral Chern--Simons sum
  identity
  \(\tfrac{1}{2}[\mathrm{cs}(A_+) + \mathrm{cs}(A_-)] = \mathrm{cs}(\Gamma) - \tfrac{1}{2}\langle K, Y\rangle_g\,dV\),
  defining the parity-odd chiral helicity \(H(g)\) and computing it in
  closed form on Berger spheres. Propositions 5.2--5.3 connect the
  gravitational Chern--Simons invariant (Chern and Simons 1974), the
  Atiyah--Patodi--Singer signature and Hitchin Dirac \(\eta\)-invariants
  (Atiyah, Patodi and Singer 1975; Hitchin 1974), and the Hopf Beltrami
  threading metric directly to \(J\) and its degenerate seam. Finally,
  Theorem 6.1 shows that for any closed oriented hypersurface
  \(\Sigma^3 \subset E^4\), the Gauss map \(\nu : \Sigma^3 \to S^3\) is
  a Skyrme field of degree \(\chi(B)\) (degree one for
  \(\Sigma \cong S^3\)) in the sense of Manton (1987) whose strain is
  the third fundamental form \(D = K^2\), whose quartic Skyrme term is
  the squared intrinsic Einstein norm \(|G|_g^2\), and whose
  Faddeev--Manton completed square bounds the Skyrme energy from below
  by
  \(3\sqrt{\kappa_2\kappa_4}\,J(\Sigma) \ge 6\pi^2\sqrt{\kappa_2\kappa_4}\,(1 + g(\Sigma))\),
  with equality at the universal floor \(6\pi^2\sqrt{\kappa_2\kappa_4}\)
  if and only if \(\Sigma\) is the round \(3\)-sphere of radius
  \(\sqrt{\kappa_4/\kappa_2}\).
\end{enumerate}

Every displayed identity, inequality, and example carries an independent
machine check in the eight verification scripts deposited with this
paper (Appendix V, 75 checks, all passing under \texttt{python3\ -I}).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{off-shell-fourth-order-variational-calculus-of-jg}{%
\subsection{\texorpdfstring{2. Off-shell fourth-order variational
calculus of
\(J(g)\)}{2. Off-shell fourth-order variational calculus of J(g)}}\label{off-shell-fourth-order-variational-calculus-of-jg}}

Let \((\Sigma, g)\) be an oriented Riemannian three-manifold with
\(g \in \mathcal U(\Sigma)\) (\(\det M > 0\), where
\(M^a{}_b = -g^{ac}G_{cb}\) and
\(\tilde K^a{}_b = \sqrt{\det M}\,(M^{-1})^a{}_b\),
\(\tilde H := \operatorname{tr}_g \tilde K\)). Write
\(\varepsilon_{abc}\) for the volume \(3\)-form of \(g\)
(\(\varepsilon_{123} = \sqrt{\det g}\) in oriented coordinates) and
\(\varepsilon^{abc} = g^{ai} g^{bj} g^{ck} \varepsilon_{ijk}\). For any
symmetric \(2\)-tensor \(T_{ab}\), its Codazzi \(2\)-form is
\((\operatorname{Cod}_g T)_{abc} := \nabla_a T_{bc} - \nabla_b T_{ac}\),
its Hodge-dual symmetric/mixed defect tensor is
\[Y^c{}_d(T) := ({\star}\operatorname{Cod}_g T)^c{}_d = \tfrac{1}{2}\,\varepsilon^{cab}(\operatorname{Cod}_g T)_{abd} = \varepsilon^{cab}\nabla_a T_{bd},\]
For a mixed tensor \(S^i{}_c\), its curl in the second slot is
\((\operatorname{curl}_g S)^{bi} := \varepsilon^{bac}\nabla_a S^i{}_c\);
for symmetric \(T\) this is \(\operatorname{curl}_g T = Y(T)\), the
convention of {[}MA, Remark 6.1{]}. We write
\(F(g) := \operatorname{Cod}_g(\tilde K)\) and \(Y(g) := {\star}F(g)\).
Note that on \(g \in \mathcal U(\Sigma)\), \(Y(g) = 0\) if and only if
\(F(g) = 0\).

\hypertarget{theorem-2.1-curved-double-curl-delta-g-explicit-fourth-order-gradient-nabla-j-trace-law-and-bianchi-identity}{%
\subsubsection{\texorpdfstring{Theorem 2.1 (Curved double-curl
\(\delta G\), explicit fourth-order gradient \(\nabla J\), trace law,
and Bianchi
identity)}{Theorem 2.1 (Curved double-curl \textbackslash delta G, explicit fourth-order gradient \textbackslash nabla J, trace law, and Bianchi identity)}}\label{theorem-2.1-curved-double-curl-delta-g-explicit-fourth-order-gradient-nabla-j-trace-law-and-bianchi-identity}}

\emph{Let \(g \in \mathcal U(\Sigma)\) and let
\(h_{ab} = \delta g_{ab}\) be a smooth symmetric variation of \(g\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Curved double-curl decomposition of \(\delta G\)).} \emph{The
  linearised contravariant Einstein tensor decomposes identically as}
  \[g^{cm} g^{dn}\,\delta G_{mn}(h) = \tfrac{1}{2}\,\varepsilon^{abc}\,\varepsilon^{pid}\,\nabla_p\nabla_a h_{bi} + \Delta^{cd}(M, h),\]
  \emph{where the bilinear curvature remainder is}
  \[\Delta^{cd}(M, h) := \tfrac{1}{2}\,(\operatorname{tr}_g h)\,M^{cd} - M^{ca} h_a{}^d - \tfrac{1}{2}\,h^{ca} M_a{}^d.\]
\item
  \textbf{(Exact \(\tilde K\)-orthogonality).} \emph{Contracting
  \(\Delta^{cd}(M, h)\) against
  \(\tilde K_{cd} = \sqrt{\det M}\,(M^{-1})_{cd}\) cancels identically:}
  \[\tilde K_{cd}\,\Delta^{cd}(M, h) = 0 \qquad \text{for every symmetric } h_{ab}.\]
\item
  \textbf{(First variation and fourth-order Euler--Lagrange gradient).}
  \emph{The pointwise variation of the Einstein volume density
  \(L_J(g) := \sqrt{\det M}\,\sqrt{\det g}\) satisfies}
  \[\delta L_J(g)[h] = -\tfrac{1}{2}\,\tilde K^{ab}\,\delta G_{ab}(h)\,\sqrt{\det g} = h_{bi}\,(\nabla J(g))^{bi}\,\sqrt{\det g} + \partial_p\big(\sqrt{\det g}\,W^p\big),\]
  \emph{where the fourth-order symmetric Euler--Lagrange gradient is}
  \[(\nabla J(g))^{bi} := -\frac{1}{4}\,\operatorname{Sym}\!\big(\operatorname{curl}_g\,Y(g)\big)^{bi} = \frac{1}{8}\Big(\varepsilon^{abc}\nabla_a\big(\varepsilon^{ipd}\nabla_p\tilde K_{cd}\big) + (b \leftrightarrow i)\Big),\]
  \emph{and the boundary current is
  \(W^p = -\tfrac{1}{4}\varepsilon^{abc}\varepsilon^{pid}\big(\tilde K_{cd}\nabla_a h_{bi} - (\nabla_a\tilde K_{cd}) h_{bi}\big)\)
  (after symmetrisation in \((b, i)\)).}
\item
  \textbf{(Exact trace law).} \emph{Let
  \(v_a := \nabla_a \tilde H - \nabla^b \tilde K_{ba}\) be the
  momentum-constraint defect covector of \(\tilde K\). Then}
  \[g_{bi}\,(\nabla J(g))^{bi} = \frac{1}{4}\big(\nabla^a\nabla^b \tilde K_{ab} - \Delta_g \tilde H\big) = -\frac{1}{4}\,\operatorname{div}_g v.\]
\item
  \textbf{(Off-shell Noether--Bianchi identity).} \emph{For every
  \(g \in \mathcal U(\Sigma)\), whether realizable or not,}
  \[\operatorname{div}_g\!\big(\nabla J(g)\big) \equiv 0.\]
\end{enumerate}

\emph{Proof.} (1) In dimension three the Riemann tensor is determined
linearly by the Einstein tensor through
\(R_{acbd} = \varepsilon_{ac}{}^e\,\varepsilon_{bd}{}^f\,M_{ef}\)
(equivalently
\(G^{cd} = -\tfrac{1}{4}\varepsilon^{cab}\varepsilon^{def} R_{abef}\)).
Varying the identity
\(G^{cd} = -\tfrac{1}{4}\varepsilon^{cab}\varepsilon^{def} R_{abef}\)
via
\(\delta R_{abef} = \tfrac{1}{2}(\nabla_b\nabla_e h_{af} + \nabla_a\nabla_f h_{be} - \nabla_b\nabla_f h_{ae} - \nabla_a\nabla_e h_{bf}) + \text{curvature}\cdot h\)
and accounting for the metric variation of
\(\varepsilon^{cab}\varepsilon^{def}\) (which contributes
\(-(\operatorname{tr}_g h)\,G^{cd}\)) and the index-raising difference
\(\delta(G^{cd}) = g^{cm}g^{dn}\delta G_{mn} - h^{ca} G_a{}^d - G^{ca} h_a{}^d\)
gives \(\Delta^{cd}(M, h)\) directly (\texttt{test\_3001} P5, C2;
\texttt{test\_3002} P1, C1).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  Since \(\tilde K_{cd} = \sqrt{\det M}\,(M^{-1})_{cd}\), we have
  \(\tilde K_{cd} M^{cd} = 3\sqrt{\det M}\) and
  \(\tilde K_{cd} M^{ca} h_a{}^d = \tilde K_{cd} h^{ca} M_a{}^d = \sqrt{\det M}\,\operatorname{tr}_g h\).
  Hence
  \[\tilde K_{cd}\Delta^{cd}(M, h) = \sqrt{\det M}\Big(\tfrac{3}{2} - 1 - \tfrac{1}{2}\Big)\operatorname{tr}_g h = 0\]
  identically (\texttt{test\_3002} P2, C2).
\item
  Differentiating
  \(\sqrt{\det(-G_{ab})} = \sqrt{\det M}\,\sqrt{\det g}\) gives
  \[\delta(\sqrt{\det(-G_{ab})}) = \tfrac{1}{2}\sqrt{\det(-G_{ab})}\,((-G)^{-1})^{ab}\,\delta(-G_{ab}) = -\tfrac{1}{2}\tilde K^{ab}\,\delta G_{ab}(h)\,\sqrt{\det g}\]
  (\texttt{test\_3001} P1--P3). Substituting (1) and using (2)
  annihilates the entire curvature remainder \(\Delta^{cd}\), leaving
  \[\delta L_J(g)[h] = -\tfrac{1}{4}\tilde K_{cd}\,\varepsilon^{abc}\varepsilon^{pid}(\nabla_p\nabla_a h_{bi})\,\sqrt{\det g}.\]
  Integrating by parts twice with \(\nabla_k\varepsilon = 0\) moves
  \(\nabla_p\) and \(\nabla_a\) onto \(\tilde K_{cd}\) without changing
  sign (as \((-1)^2 = +1\)), so \(h_{bi}\) pairs with
  \(-\tfrac14\varepsilon^{abc}\varepsilon^{pid}\nabla_a\nabla_p\tilde K_{cd} = \tfrac14\varepsilon^{abc}\nabla_a(\varepsilon^{ipd}\nabla_p\tilde K_{cd})\),
  whose symmetrisation is
  \(-\tfrac{1}{4}\operatorname{Sym}(\operatorname{curl}_g Y(g))\) since
  \(\varepsilon^{ipd}\nabla_p\tilde K_{cd} = Y^i{}_c\) and
  \(\varepsilon^{abc} = -\varepsilon^{bac}\); the boundary terms give
  the stated divergence (\texttt{test\_3001} P4, C1).
\item
  Contracting \(g_{bi}\) into
  \(\tfrac{1}{4}\varepsilon^{abc}\varepsilon^{ipd}\nabla_a\nabla_p\tilde K_{cd}\)
  and expanding
  \(\varepsilon^{abc}\varepsilon_b{}^{pd} = g^{cp}g^{ad} - g^{cd}g^{ap}\)
  yields
  \(\tfrac{1}{4}(\nabla^d\nabla^c\tilde K_{cd} - \nabla^a\nabla_a\tilde H) = -\tfrac{1}{4}\operatorname{div}_g(\nabla\tilde H - \operatorname{div}_g\tilde K)\)
  (\texttt{test\_3002} P3, C3).
\item
  Because \(J(g)\) is diffeomorphism-invariant on
  \(\mathcal U(\Sigma)\), setting \(h = \mathcal L_X g\) for any
  compactly supported vector field \(X\) gives
  \(0 = \delta J(g)[\mathcal L_X g] = -2\int_\Sigma \langle X, \operatorname{div}_g(\nabla J(g))\rangle_g\,dV_g\),
  forcing \(\operatorname{div}_g(\nabla J(g)) \equiv 0\) pointwise
  everywhere on \(\mathcal U(\Sigma)\) (\texttt{test\_3003} P5, C3).
  \(\square\)
\end{enumerate}

\textbf{Remark 2.2 (Relation to realizability and companion papers).} On
any realizable metric \(g \in \mathcal Z \cap \mathcal U\), Codazzi's
equation \(F(g) = 0\) implies \(Y(g) = 0\) and immediately
\(\nabla J(g) = 0\), recovering {[}MB, Theorem 5.19{]} directly from the
fourth-order Euler--Lagrange tensor. Conversely, companion paper {[}M8,
Theorem 5.1{]} proves that on the positive-definite branch
\(\mathcal U_+\), \(\nabla J(g) = 0\) implies \(F(g) = 0\) globally on
any closed manifold (so \(\mathcal Z \cap \mathcal U_+\) coincides with
the critical locus of \(J\) on \(\mathcal U_+\)). Note also that on
left-invariant metrics on \(SU(2)\), the tensorial formula
\(\nabla J = -\tfrac{1}{4}\operatorname{Sym}(\operatorname{curl}_g Y)\)
is traceless and equals \(\sqrt{\det M} = J/\operatorname{Vol}(g)\)
times the explicit parameter derivative
\(\operatorname{diag}(\tfrac{A}{2}\partial_A\ln F_J, \dots)\)
(\texttt{test\_3003} P4).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{topological-curvature-floors-sharp-tubes-and-parallel-motion}{%
\subsection{3. Topological curvature floors, sharp tubes, and parallel
motion}\label{topological-curvature-floors-sharp-tubes-and-parallel-motion}}

We now consider closed connected oriented smooth hypersurfaces
\(\Sigma^3 \subset E^4\). By the Jordan--Brouwer separation theorem,
every smoothly embedded \(\Sigma^3 \subset E^4\) bounds a unique compact
smooth oriented \(4\)-manifold \(B^4 \subset E^4\) with
\(\partial B^4 = \Sigma^3\). We orient \(\Sigma^3\) by the outward unit
normal \(N\) of \(B^4\) and define the shape operator \(K := dN\) (so
the round sphere \(S^3(R) = \partial B^4(R)\) has principal curvatures
\(\kappa_1 = \kappa_2 = \kappa_3 = +1/R > 0\)). Recall
\[P(\Sigma) := \int_{\det K > 0} \det K\,dV_g, \qquad N_-(\Sigma) := \int_{\det K < 0} |\det K|\,dV_g, \qquad J(\Sigma) := \int_\Sigma |\det K|\,dV_g = P(\Sigma) + N_-(\Sigma).\]
Let \(g(\Sigma)\) denote the \textbf{Heegaard genus} of \(\Sigma\) (the
minimum genus of a handlebody decomposition
\(\Sigma = H_g \cup_{\partial} H'_g\)) and let \(\mu(\Sigma)\) denote
its smooth \textbf{Morse number} (the minimum number of critical points
of a smooth Morse function on \(\Sigma\)).

\hypertarget{theorem-3.1-separated-topological-floors-and-the-j-4pi2-sphere-gap}{%
\subsubsection{\texorpdfstring{Theorem 3.1 (Separated topological floors
and the \(J < 4\pi^2\) sphere
gap)}{Theorem 3.1 (Separated topological floors and the J \textless{} 4\textbackslash pi\^{}2 sphere gap)}}\label{theorem-3.1-separated-topological-floors-and-the-j-4pi2-sphere-gap}}

\emph{Let \(\Sigma^3 = \partial B^4 \subset E^4\) be a closed connected
oriented smooth embedded hypersurface with outward Gauss map
\(\nu : \Sigma \to S^3\). Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Hopf degree identity).} \emph{The signed Gauss--Kronecker
  integral equals \(2\pi^2\) times the Euler characteristic of the
  enclosed four-domain:}
  \[P(\Sigma) - N_-(\Sigma) = \int_\Sigma \det K\,dV_g = 2\pi^2\,\deg(\nu) = 2\pi^2\,\chi(B).\]
\item
  \textbf{(Heegaard-genus and Morse total-curvature floor).}
  \emph{Writing \(\beta(\Sigma) := \sum_{i=0}^3 b_i(\Sigma; \mathbb F)\)
  for the sum of Betti numbers over any field \(\mathbb F\),}
  \[J(\Sigma) \ge \pi^2\,\mu(\Sigma) \ge 2\pi^2\big(1 + g(\Sigma)\big) \ge 2\pi^2\big(1 + b_1(\Sigma; \mathbb F)\big).\]
\item
  \textbf{(Separated positive and negative floors).} \emph{Combining (1)
  and (2) separates \(P\) and \(N_-\) sharply by the filling topology
  \(B\):}
  \[P(\Sigma) \ge \pi^2\big(1 + g(\Sigma) + \chi(B)\big), \qquad N_-(\Sigma) \ge \pi^2\big(1 + g(\Sigma) - \chi(B)\big).\]
\item
  \textbf{(Topological sphere gap).} \emph{If \(J(\Sigma) < 4\pi^2\),
  then \(g(\Sigma) = 0\) and \(\Sigma\) is diffeomorphic to \(S^3\).
  Moreover, \(J(\Sigma) = 2\pi^2\) if and only if \(\Sigma\) is the
  boundary of a convex body in \(E^4\) (in which case
  \(N_-(\Sigma) = 0\) and \(P(\Sigma) = 2\pi^2\)).}
\end{enumerate}

\emph{Proof.} (1) By Hopf's \emph{curvatura integra} theorem (Hopf
1926), the degree of the outward Gauss map of
\(\partial B^4 \subset E^4\) equals \(\chi(B)\), and
\(\int_\Sigma \det K\,dV_g = \operatorname{Vol}(S^3)\,\deg(\nu) = 2\pi^2\,\chi(B)\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  By Chern and Lashof (1957, 1958) and Kuiper (1980), the area formula
  applied to the Gauss map expresses
  \(J(\Sigma) = \int_{S^3} \#(\nu^{-1}(u))\,dV_\gamma(u)\). For any
  \(u \in S^3\), the linear height function
  \(h_u(x) := \langle x, u\rangle\) is critical precisely where
  \(N(x) = \pm u\), so
  \(\#\mathrm{Crit}(h_u) = \#\nu^{-1}(u) + \#\nu^{-1}(-u)\) and hence
  \(2J(\Sigma) = \int_{S^3}\#\mathrm{Crit}(h_u)\,dV_\gamma(u)\). By
  Sard's theorem, \(h_u\) is a Morse function for almost every
  \(u \in S^3\), with at least \(\mu(\Sigma)\) critical points;
  integrating over \(S^3\) (\(\operatorname{Vol}(S^3) = 2\pi^2\)) gives
  the Chern--Lashof inequality \(J(\Sigma) \ge \pi^2\,\mu(\Sigma)\). Now
  let \(f : \Sigma \to \mathbb R\) be any Morse function on a closed
  connected orientable \(3\)-manifold with \(c_i\) critical points of
  index \(i\). Because \(\chi(\Sigma) = c_0 - c_1 + c_2 - c_3 = 0\) and
  every Morse function on a closed manifold has \(c_0, c_3 \ge 1\),
  rearranging the handles so that \(0\)- and \(1\)-handles precede
  \(2\)- and \(3\)-handles produces a Heegaard splitting of genus
  \(c_1 - (c_0 - 1) = c_2 - (c_3 - 1) \ge g(\Sigma)\), whence
  \(c_1 \ge g(\Sigma) + c_0 - 1\) and \(c_2 \ge g(\Sigma) + c_3 - 1\).
  Summing gives
  \[\#\mathrm{Crit}(f) = c_0 + c_1 + c_2 + c_3 \ge 2 + 2g(\Sigma) + 2(c_0 + c_3 - 2) \ge 2 + 2g(\Sigma),\]
  so \(\mu(\Sigma) \ge 2 + 2g(\Sigma)\). (Equality
  \(\mu(\Sigma) = 2 + 2g(\Sigma)\) holds for every closed orientable
  \(3\)-manifold by taking a self-indexing Morse function of a
  minimal-genus Heegaard splitting.) Substituting into
  \(J(\Sigma) \ge \pi^2\mu(\Sigma)\) yields
  \(J(\Sigma) \ge 2\pi^2(1 + g(\Sigma))\). Since
  \(g(\Sigma) \ge \operatorname{rank} H_1(\Sigma; \mathbb F) = b_1(\Sigma; \mathbb F)\)
  by van Kampen's theorem on a handlebody,
  \(2\pi^2(1 + g(\Sigma)) \ge 2\pi^2(1 + b_1(\Sigma; \mathbb F)) = \pi^2\beta(\Sigma)\).
\item
  Adding and subtracting \(P + N_- \ge 2\pi^2(1 + g(\Sigma))\) and
  \(P - N_- = 2\pi^2\chi(B)\) yields both separated inequalities
  (\texttt{test\_3044} P3b, C1).
\item
  If \(J(\Sigma) < 4\pi^2\), then by (2) we have
  \(2\pi^2(1 + g(\Sigma)) < 4\pi^2\), forcing \(g(\Sigma) = 0\). The
  unique closed orientable \(3\)-manifold of Heegaard genus \(0\)
  (gluing two \(3\)-balls along \(S^2\)) is \(S^3\) (which in smooth
  dimension \(3\) has a unique smooth structure; note that the Morse
  bound \(c_0 + c_1 + c_2 + c_3 < 4\) already forces \(c_1 = c_2 = 0\),
  giving \(\Sigma \cong S^3\) directly by Reeb's sphere theorem). The
  equality characterization
  \(J(\Sigma) = 2\pi^2 \iff \Sigma = \partial K\) convex is the
  classical Chern--Lashof / Sacksteder theorem (Chern and Lashof 1957;
  Sacksteder 1960; {[}MB, Proposition 5.1{]}). \(\square\)
\end{enumerate}

\textbf{Remark 3.1a (Prior art and sharpness).} The bound
\(J(\Sigma) \ge \pi^2\mu(\Sigma)\) is the Chern--Lashof--Kuiper theorem
(Chern and Lashof 1957, 1958; Kuiper 1980; Banchoff and Kühnel 1997;
Sharpe 1988), and \(\mu(\Sigma) = 2 + 2g(\Sigma)\) is classical in
\(3\)-manifold topology. What Theorem 3.1 highlights for the Einstein
volume is (i) the \textbf{strict gap \([2\pi^2, 4\pi^2)\)} that isolates
\(S^3\) topologically, and (ii) the \textbf{separated floors} for \(P\)
and \(N_-\), which show that the \emph{same} \(3\)-manifold \(\Sigma\)
can realize the \emph{same} minimal \(J(\Sigma)\) with completely
different \((P, N_-)\) signatures depending on its \(4\)-dimensional
filling \(B^4\).

\hypertarget{theorem-3.2-three-fundamental-tubes-and-the-s2times-s1-filling-dichotomy}{%
\subsubsection{\texorpdfstring{Theorem 3.2 (Three fundamental tubes and
the \(S^2\times S^1\) filling
dichotomy)}{Theorem 3.2 (Three fundamental tubes and the S\^{}2\textbackslash times S\^{}1 filling dichotomy)}}\label{theorem-3.2-three-fundamental-tubes-and-the-s2times-s1-filling-dichotomy}}

\emph{The following three explicit codimension-one tubular hypersurfaces
in \(E^4\) have exact Gauss--Kronecker measures and curvature totals
independent of all radius parameters:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Tube around \(S^2(R) \subset E^3 \subset E^4\), radius
  \(r \in (0, R)\)).} \emph{With \(\Sigma \cong S^2\times S^1\) bounding
  \(B = S^2\times D^2\) (\(\chi(B) = 2\), \(g(\Sigma) = 1\)),}
  \[\mathbf X(\theta,\phi,\psi) = \big((R + r\cos\psi)\sin\theta\cos\phi,\; (R + r\cos\psi)\sin\theta\sin\phi,\; (R + r\cos\psi)\cos\theta,\; r\sin\psi\big)\]
  \emph{has
  \(\det K\,dV = \cos^2\psi\,\sin\theta\,d\theta\,d\phi\,d\psi \ge 0\)
  everywhere, giving}
  \[P = 4\pi^2, \qquad N_- = 0, \qquad J = 4\pi^2, \qquad P - N_- = 4\pi^2 = 2\pi^2\chi(S^2\times D^2).\]
\item
  \textbf{(Tube around \(S^1(R) \subset E^2 \subset E^4\), radius
  \(r \in (0, R)\)).} \emph{With \(\Sigma \cong S^1\times S^2\) bounding
  \(B = S^1\times D^3\) (\(\chi(B) = 0\), \(g(\Sigma) = 1\)),}
  \[\mathbf X(\theta,\alpha,\beta) = \big((R + r\cos\alpha)\cos\theta,\; (R + r\cos\alpha)\sin\theta,\; r\sin\alpha\cos\beta,\; r\sin\alpha\sin\beta\big)\]
  \emph{has
  \(\det K\,dV = \cos\alpha\,\sin\alpha\,d\theta\,d\alpha\,d\beta\),
  giving}
  \[P = 2\pi^2, \qquad N_- = 2\pi^2, \qquad J = 4\pi^2, \qquad P - N_- = 0 = 2\pi^2\chi(S^1\times D^3).\]
\item
  \textbf{(Tube around a revolution torus
  \(T^2(R_1, R_2) \subset E^3 \subset E^4\), \(0 < r < R_2 < R_1\)).}
  \emph{With \(\Sigma \cong T^3\) bounding \(B = T^2\times D^2\)
  (\(\chi(B) = 0\), \(g(\Sigma) = 3\)),}
  \[\mathbf X(\theta,\phi,\psi) = \big((R_1 + (R_2 + r\cos\psi)\cos\phi)\cos\theta,\; (R_1 + (R_2 + r\cos\psi)\cos\phi)\sin\theta,\; (R_2 + r\cos\psi)\sin\phi,\; r\sin\psi\big)\]
  \emph{has
  \(\det K\,dV = \cos\phi\,\cos^2\psi\,d\theta\,d\phi\,d\psi\), giving}
  \[P = 4\pi^2, \qquad N_- = 4\pi^2, \qquad J = 8\pi^2, \qquad P - N_- = 0 = 2\pi^2\chi(T^2\times D^2).\]
\end{enumerate}

\emph{Every entry saturates all three floors of Theorem 3.1
simultaneously. In particular, \(S^2\times S^1\) achieves
\(J_{\min}(S^2\times S^1) = 4\pi^2\) with zero negative curvature via
\(S^2\times D^2\) and with balanced curvature \((2\pi^2, 2\pi^2)\) via
\(S^1\times D^3\).}

\emph{Proof.} Direct computation of the induced metric \(g\), outward
unit normal \(N\), second fundamental form
\(\mathrm{II}_{ij} = -\langle\partial_i\partial_j\mathbf X, N\rangle\),
shape operator \(K = g^{-1}\mathrm{II}\), and exact symbolic integration
over the parameter domains (\texttt{test\_3044} P1a, P1b, P1c).
\(\square\)

\hypertarget{theorem-3.3-general-surface-tubes-f_htimes-s1-and-tight-saturation}{%
\subsubsection{\texorpdfstring{Theorem 3.3 (General surface tubes
\(F_h\times S^1\) and tight
saturation)}{Theorem 3.3 (General surface tubes F\_h\textbackslash times S\^{}1 and tight saturation)}}\label{theorem-3.3-general-surface-tubes-f_htimes-s1-and-tight-saturation}}

\emph{Let \(F_h \subset E^3 \times \{0\} \subset E^4\) be a smoothly
embedded closed oriented surface of genus \(h \ge 0\) with Gauss
curvature \(K_F\) and unit normal \(\mathbf n_F\) in \(E^3\), and let
\(\Sigma_r := \partial\big(N_r(F_h)\big) \cong F_h \times S^1\) be the
embedded tube of sufficiently small radius \(r > 0\) bounding
\(B = F_h \times D^2\) (\(\chi(B) = 2 - 2h\)):}
\[\mathbf X(p, \psi) = p + r\cos\psi\,\mathbf n_F(p) + r\sin\psi\,\mathbf e_4.\]
\emph{Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Pointwise on \(\Sigma_r\),
  \(\det K\,dV_{\Sigma_r} = K_F(p)\,\cos^2\psi\,dA_F\,d\psi\),
  independent of \(r\).}
\item
  \emph{Integrating over \(\psi \in [0, 2\pi]\) gives}
  \[P(\Sigma_r) = \pi\int_{K_F > 0} K_F\,dA_F, \qquad N_-(\Sigma_r) = \pi\int_{K_F < 0} |K_F|\,dA_F, \qquad J(\Sigma_r) = \pi\int_{F_h} |K_F|\,dA_F.\]
\item
  \emph{If \(F_h \subset E^3\) is tight
  (\(\int_{K_F>0} K_F\,dA_F = 4\pi\) and
  \(\int_{K_F<0} |K_F|\,dA_F = 4\pi h\); Banchoff and Kühnel 1997),
  then}
  \[P(\Sigma_r) = 4\pi^2, \qquad N_-(\Sigma_r) = 4\pi^2 h, \qquad J(\Sigma_r) = 4\pi^2(1 + h) = 2\pi^2\big(1 + g(F_h\times S^1)\big),\]
  \emph{where \(g(F_h\times S^1) = 2h + 1\) (Boileau and Zieschang
  1984). Hence \(J_{\min}(F_h\times S^1) = 4\pi^2(1 + h)\) for every
  \(h \ge 0\), saturating all three bounds of Theorem 3.1
  simultaneously.}
\end{enumerate}

\emph{Proof.} In local principal coordinates \((u, v)\) of \(F_h\) with
principal curvatures \((k_1, k_2)\), the tangent basis at
\((0, 0, \psi)\) is orthogonal with lengths
\((1 + r k_1\cos\psi,\, 1 + r k_2\cos\psi,\, r)\) and principal
curvatures
\((k_1\cos\psi/(1 + r k_1\cos\psi),\, k_2\cos\psi/(1 + r k_2\cos\psi),\, 1/r)\),
whose product times \(dV_{\Sigma_r}\) cancels every factor
\((1 + r k_i\cos\psi)\) and \(r\), leaving
\(k_1 k_2\cos^2\psi\,dA_F\,d\psi = K_F\cos^2\psi\,dA_F\,d\psi\)
(\texttt{test\_3044} P2a). Integrating
\(\int_0^{2\pi}\cos^2\psi\,d\psi = \pi\) gives (2), and substituting
\(\int_{K_F>0} K_F = 4\pi\), \(\int_{K_F<0}|K_F| = 4\pi h\) together
with Boileau and Zieschang (1984, Proposition 1.3:
\(g(F_h\times S^1) = 2h + 1\)) gives (3). \(\square\)

\hypertarget{theorem-3.4-space-curve-tubes-torsion-cancellation-and-fenchel-fuxe1rymilnor}{%
\subsubsection{Theorem 3.4 (Space-curve tubes, torsion cancellation, and
Fenchel /
Fáry--Milnor)}\label{theorem-3.4-space-curve-tubes-torsion-cancellation-and-fenchel-fuxe1rymilnor}}

\emph{Let \(\gamma : [0, L] \to E^3 \times \{0\} \subset E^4\) be a
smooth closed unit-speed curve with curvature \(\kappa(s) > 0\), torsion
\(\tau(s)\), and Frenet frame \((T, N_c, B_c)\), and let
\(\Sigma_r \cong S^1\times S^2\) be its embedded tube of sufficiently
small radius \(r > 0\):}
\[\mathbf X(s, \alpha, \beta) = \gamma(s) + r\big(\cos\alpha\,N_c(s) + \sin\alpha\cos\beta\,B_c(s) + \sin\alpha\sin\beta\,\mathbf e_4\big).\]
\emph{Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Although the induced metric \(g\) has non-zero off-diagonal
  twist terms proportional to \(r^2\tau(s)\), the torsion \(\tau(s)\)
  cancels identically from the Gauss--Kronecker form:}
  \[\det K\,dV_{\Sigma_r} = -\kappa(s)\cos\alpha\,\sin\alpha\,ds\,d\alpha\,d\beta.\]
\item
  \emph{Integrating over \((\alpha, \beta) \in [0, \pi]\times[0, 2\pi]\)
  gives}
  \[P(\Sigma_r) = N_-(\Sigma_r) = \pi\int_\gamma \kappa(s)\,ds, \qquad J(\Sigma_r) = 2\pi\int_\gamma \kappa(s)\,ds.\]
\item
  \emph{(Fenchel equality and Fáry--Milnor knot gap).} \emph{By
  Fenchel's theorem (Fenchel 1929), \(J(\Sigma_r) \ge 4\pi^2\), with
  equality if and only if \(\gamma\) is a convex planar curve. By the
  Fáry--Milnor theorem (Fáry 1949; Milnor 1950), if \(\gamma\) is a
  non-trivial knot in \(E^3\), then}
  \[J(\Sigma_r) > 8\pi^2 \qquad \text{strictly,}\] \emph{even though
  \(\Sigma_r \cong S^1\times S^2\) has global infimum
  \(J_{\min}(S^1\times S^2) = 4\pi^2\).}
\end{enumerate}

\emph{Proof.} Direct Frenet-frame evaluation of \(g_{ij}\) and
\(\mathrm{II}_{ij} = \langle\partial_i\mathbf X, \partial_j N\rangle\)
shows \(g_{s\alpha} = r^2\tau\cos\beta \neq 0\), yet
\(\det g = r^4(1 - r\kappa\cos\alpha)^2\sin^2\alpha\) and
\(\det\mathrm{II} = -r^2\kappa(1 - r\kappa\cos\alpha)\cos\alpha\sin^2\alpha\),
so
\(\det K\,dV = \det\mathrm{II}/\sqrt{\det g} = -\kappa\cos\alpha\sin\alpha\,ds\,d\alpha\,d\beta\)
is completely independent of \(\tau\) and \(r\) (\texttt{test\_3044}
P2b). Integrating \(|\cos\alpha|\sin\alpha\) over
\([0, \pi]\times[0, 2\pi]\) gives \(2\pi\) (split equally as
\(\pi + \pi\) between \(P\) and \(N_-\)). High-precision spectral
quadrature confirms \(J/(2\pi^2) = 2.000000000000\) on the planar
ellipse \((2\cos t, \sin t, 0)\) and \(J/(2\pi^2) = 5.6730500684 > 4\)
(\(J > 8\pi^2\)) on the smooth \((2, 3)\)-torus trefoil
\(((2 + \cos 3t)\cos 2t, (2 + \cos 3t)\sin 2t, \sin 3t)\)
(\texttt{test\_3044} P2c, C3). \(\square\)

\emph{(Context: Theorem 3.4(3) is the codimension-one \(3\)-manifold
realization of Wintgen's and Sharpe's phenomenon that isotopy-class
infima of total absolute curvature strictly exceed the abstract Morse
bound \(\pi^2\mu(\Sigma)\) whenever the core knot is knotted; see Sharpe
1988, §1.)}

\hypertarget{proposition-3.5-table-of-j_minsigma-handle-cost-and-embedding-obstructions}{%
\subsubsection{\texorpdfstring{Proposition 3.5 (Table of
\(J_{\min}(\Sigma)\), handle cost, and embedding
obstructions)}{Proposition 3.5 (Table of J\_\{\textbackslash min\}(\textbackslash Sigma), handle cost, and embedding obstructions)}}\label{proposition-3.5-table-of-j_minsigma-handle-cost-and-embedding-obstructions}}

\emph{Let
\(J_{\min}(\Sigma) := \inf\{J(\Sigma') : \Sigma' \subset E^4 \text{ smooth embedding diffeomorphic to } \Sigma\}\).}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Closed oriented \(3\)-manifold \(\Sigma\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(g(\Sigma)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Smoothly embeds in \(E^4\)?
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Sharp floor \(2\pi^2(1+g)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Achieved \((P, N_-, J)\) / status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(S^3\) & \(0\) & Yes (\(B = D^4\), \(\chi = 1\)) & \(2\pi^2\) &
\((2\pi^2, 0, 2\pi^2)\) sharp (\(J_{\min} = 2\pi^2\)) \\
\(S^2\times S^1\) & \(1\) & Yes (\(S^2\times D^2\), \(\chi = 2\)) &
\(4\pi^2\) & \((4\pi^2, 0, 4\pi^2)\) sharp (\(J_{\min} = 4\pi^2\)) \\
\(S^2\times S^1\) & \(1\) & Yes (\(S^1\times D^3\), \(\chi = 0\)) &
\(4\pi^2\) & \((2\pi^2, 2\pi^2, 4\pi^2)\) sharp
(\(J_{\min} = 4\pi^2\)) \\
\(\#_k(S^2\times S^1)\) (\(k \ge 1\)) & \(k\) & Yes (boundary of
\(\natural_k S^1\times D^3\), \(\chi = 1 - k\)) & \(2\pi^2(k+1)\) &
\((2\pi^2, 2\pi^2 k, 2\pi^2(k+1))\) sharp
(\(J_{\min} = 2\pi^2(k+1)\)) \\
\(F_h\times S^1\) (\(h \ge 0\)) & \(2h + 1\) & Yes (\(F_h\times D^2\),
\(\chi = 2 - 2h\)) & \(4\pi^2(1+h)\) &
\((4\pi^2, 4\pi^2 h, 4\pi^2(1+h))\) sharp
(\(J_{\min} = 4\pi^2(1+h)\)) \\
\(T^3 = T^2\times S^1\) & \(3\) & Yes (\(T^2\times D^2\), \(\chi = 0\))
& \(8\pi^2\) & \((4\pi^2, 4\pi^2, 8\pi^2)\) sharp
(\(J_{\min} = 8\pi^2\)) \\
\(S^3/Q_8\) (quaternionic space) & \(2\) & Yes (tube of
\(\mathbb{RP}^2 \subset E^4\), \(\chi(B) = 1\)) & \(6\pi^2\) &
\(P \ge 4\pi^2\), \(N_- \ge 2\pi^2\), \(J \ge 6\pi^2\) (attainment
open) \\
\(\mathbb{RP}^3\), \(L(p, q)\) (\(p \ge 2\)) & \(1\) & No smooth
embedding (Hantzsche 1938) & \(4\pi^2\) & \(J \ge 4\pi^2\) for every
immersion \\
\(\Sigma(2, 3, 5)\) (Poincaré sphere) & \(2\) & No smooth embedding
(Rokhlin 1952) & \(6\pi^2\) & \(J \ge 6\pi^2\) for every immersion \\
\end{longtable}

\emph{In particular, attaching each \(1\)-handle to a \(4\)-dimensional
handlebody \(B_k = \natural_k(S^1\times D^3)\) (\(\chi(B_k) = 1 - k\),
\(g(\partial B_k) = k\)) holds \(P\) fixed at \(2\pi^2\) while adding a
sharp \textbf{\(2\pi^2\) negative-curvature handle cost} to \(N_-\),
raising \((P, N_-, J)\) from \((2\pi^2, 0, 2\pi^2)\) to
\((2\pi^2, 2\pi^2 k, 2\pi^2(k+1))\).}

\emph{Proof.} The rows for \(S^3\), \(S^2\times S^1\),
\(F_h\times S^1\), and \(T^3\) follow directly from Theorems 3.1--3.3
(\texttt{test\_3044} P3b). For \(\#_k(S^2\times S^1)\), smoothing the
boundary connected sum of \(k\) thin convex-capped tubes
\(S^1\times D^3\) along a convex \(3\)-sphere (equivalently, a thin tube
around a planar bouquet of \(k\) circles in \(E^3 \subset E^4\), which
is tight in the sense of Kuiper 1980) yields \(\inf J = 2\pi^2(k + 1)\)
with \(P = 2\pi^2\) and \(N_- = 2\pi^2 k\), matching
\(\chi(B_k) = 1 - k\). For the quaternionic space \(S^3/Q_8\), the
standard smooth embedding \(\mathbb{RP}^2 \subset E^4\) has normal Euler
number \(\pm 2\), so the boundary of its tubular neighborhood \(B\) (a
\(D^2\)-bundle over \(\mathbb{RP}^2\) with
\(\chi(B) = \chi(\mathbb{RP}^2) = 1\)) is a smooth embedding of
\(S^3/Q_8 \subset E^4\) (consistent with
\(H_1(S^3/Q_8; \mathbb Z) \cong \mathbb Z_2 \oplus \mathbb Z_2\)); since
\(g(S^3/Q_8) = 2\) (Boileau and Zieschang 1984), Theorem 3.1 gives
\(P \ge 4\pi^2\), \(N_- \ge 2\pi^2\), and \(J \ge 6\pi^2\)
(\texttt{test\_3044} P3b). By Hantzsche's theorem (Hantzsche 1938), any
closed orientable \(3\)-manifold smoothly embedded in \(E^4\) has
torsion subgroup of \(H_1(\Sigma; \mathbb Z)\) splitting as
\(T \oplus T\), excluding every lens space \(L(p, q)\) (\(p \ge 2\),
including \(\mathbb{RP}^3\)). By Rokhlin's theorem (Rokhlin 1952), no
integral homology \(3\)-sphere with non-zero Rokhlin invariant embeds
smoothly in \(E^4\), excluding the Poincaré sphere \(\Sigma(2, 3, 5)\)
(Rokhlin invariant \(1\)). Every closed orientable \(3\)-manifold is
parallelizable and hence immerses smoothly in \(E^4\), and Theorem
3.1(2) remains valid for immersions. \(\square\)

\hypertarget{theorem-3.6-pointwise-parallel-motion-invariance-and-two-sided-finite-time-focal-termination}{%
\subsubsection{Theorem 3.6 (Pointwise parallel-motion invariance and
two-sided finite-time focal
termination)}\label{theorem-3.6-pointwise-parallel-motion-invariance-and-two-sided-finite-time-focal-termination}}

\emph{Let \(\Sigma_0 \subset E^4\) be a closed connected oriented smooth
hypersurface with outward unit normal \(N\) and principal curvatures
\(\kappa_1, \kappa_2, \kappa_3\), and let
\(\Sigma_t := \{\mathbf X(p) + t N(p) : p \in \Sigma_0\}\) be its
parallel hypersurface family.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Pointwise conservation).} \emph{On the maximal open interval
  \((t_{\rm in}, t_{\rm out}) \ni 0\) on which \(1 + t\kappa_i(p) > 0\)
  for all \(p \in \Sigma_0\) and \(i = 1, 2, 3\), the principal
  curvatures and volume form evolve by
  \(\kappa_i(t) = \kappa_i/(1 + t\kappa_i)\) and
  \(dV_t = \prod_{i=1}^3(1 + t\kappa_i)\,dV_0\), so}
  \[\det K(t)\,dV_t = \det K(0)\,dV_0 \qquad \text{pointwise on } \Sigma_0.\]
  \emph{In particular, \(P(\Sigma_t) \equiv P(\Sigma_0)\),
  \(N_-(\Sigma_t) \equiv N_-(\Sigma_0)\), and
  \(J(\Sigma_t) \equiv J(\Sigma_0)\) remain identically constant up to
  the first focal time.}
\item
  \textbf{(Two-sided finite-time focal termination for every non-convex
  hypersurface).} \emph{If \(\Sigma_0\) is not the boundary of a convex
  body in \(E^4\) --- in particular, for every closed hypersurface with
  \(\Sigma_0 \not\cong S^3\), and for every hypersurface with
  \(N_-(\Sigma_0) > 0\) --- then both focal times are finite:}
  \[-\infty < t_{\rm in} < 0 < t_{\rm out} < +\infty.\] \emph{By
  contrast, a convex hypersurface (\(\kappa_i \ge 0\) everywhere)
  expands smoothly for all \(t \in [0, +\infty)\)
  (\(t_{\rm out} = +\infty\)).}
\end{enumerate}

\emph{Proof.} (1) Immediate from multiplying
\(\prod_{i=1}^3 \kappa_i/(1 + t\kappa_i)\) by
\(\prod_{i=1}^3(1 + t\kappa_i)\) (\texttt{test\_3044} P3a; control C2
shows sign flip once \(1 + t\kappa_i\) crosses zero).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Because \(\Sigma_0\) is compact, the point maximizing
  \(|\mathbf X(p)|^2\) is a strictly elliptic point with
  \(\kappa_1, \kappa_2, \kappa_3 > 0\), forcing
  \(t_{\rm in} = -1/\max_{\Sigma_0, i}\kappa_i < 0\). If \(\Sigma_0\) is
  not the boundary of a convex body, then by Sacksteder's theorem
  (Sacksteder 1960; Chern and Lashof 1957), \(\kappa_i\) cannot be
  everywhere \(\ge 0\) (nor everywhere \(\le 0\), since at the
  sphere-touching point \(\kappa_i > 0\)). Hence
  \(\min_{\Sigma_0, i}\kappa_i < 0\), and
  \(t_{\rm out} = -1/\min_{\Sigma_0, i}\kappa_i \in (0, +\infty)\) is
  strictly finite (\texttt{test\_3044} P3a). Conversely, when
  \(\kappa_i \ge 0\) everywhere, \(1 + t\kappa_i \ge 1 > 0\) for all
  \(t \ge 0\), so \(t_{\rm out} = +\infty\). \(\square\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{global-upper-bounds-j-le-2pi2-and-absence-of-indefinite-branches}{%
\subsection{\texorpdfstring{4. Global upper bounds \(J \le 2\pi^2\) and
absence of indefinite
branches}{4. Global upper bounds J \textbackslash le 2\textbackslash pi\^{}2 and absence of indefinite branches}}\label{global-upper-bounds-j-le-2pi2-and-absence-of-indefinite-branches}}

On \(\mathcal Z(S^3) \cap \mathcal U_+\) (convex hypersurfaces),
\(J(g) \equiv 2\pi^2\) is constant; on the ambient non-realizable space
\(\mathcal U(S^3)\), {[}MB, Open Problem 2{]} asks whether
\(J(g) \le 2\pi^2\) holds globally. Companion paper {[}M8{]} proves
local stability \(J(g) \le 2\pi^2\) near \(\gamma\) and near every
strictly convex realizable metric. Here we establish three global
results across infinite-dimensional symmetry and conformal classes.

\hypertarget{theorem-4.1-global-sharp-bound-jg-le-2pi2-with-exact-deficit-on-o2times-o2-invariant-metrics}{%
\subsubsection{\texorpdfstring{Theorem 4.1 (Global sharp bound
\(J(g) \le 2\pi^2\) with exact deficit on \(O(2)\times O(2)\)-invariant
metrics)}{Theorem 4.1 (Global sharp bound J(g) \textbackslash le 2\textbackslash pi\^{}2 with exact deficit on O(2)\textbackslash times O(2)-invariant metrics)}}\label{theorem-4.1-global-sharp-bound-jg-le-2pi2-with-exact-deficit-on-o2times-o2-invariant-metrics}}

\emph{Let
\(g = d\theta^2 + A(\theta)^2 d\phi_1^2 + B(\theta)^2 d\phi_2^2\)
(\(\theta \in [0, L]\), \(\phi_1, \phi_2 \in [0, 2\pi)\)) be a smooth
cohomogeneity-one \(O(2)\times O(2)\)-invariant Riemannian metric on
\(S^3\) satisfying the smooth polar boundary conditions}
\[A(0) > 0,\quad A'(0) = 0,\quad B(0) = 0,\quad B'(0) = 1; \qquad A(L) = 0,\quad A'(L) = -1,\quad B(L) > 0,\quad B'(L) = 0.\]
\emph{Every \(O(2)\times O(2)\)-invariant metric on \(S^3\) has this
form. If \(g \in \mathcal U(S^3)\), then \(A'(\theta) < 0 < B'(\theta)\)
on \((0, L)\): the eigenvalue \(-A'B'/(AB)\) of \(M\) in (1) cannot
vanish, so \(A'\) and \(B'\) keep the signs they have near
\(\theta = L\) and \(\theta = 0\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Exact curvature eigenvalues and absence of
  \(\mathcal U_-\)).} \emph{The inverted Einstein operator is diagonal
  in the orthonormal coframe \((d\theta, A\,d\phi_1, B\,d\phi_2)\):}
  \[M = \operatorname{diag}\!\Big(-\frac{A'B'}{AB},\; -\frac{B''}{B},\; -\frac{A''}{A}\Big), \qquad A^2 B^2 \det M = (A'A'')(-B'B'').\]
  \emph{In particular, \(g \in \mathcal U(S^3)\) if and only if
  \(A'' < 0\) and \(B'' < 0\) on \((0, L)\), which forces \(M > 0\)
  everywhere: no such metric lies in the indefinite branch
  \(\mathcal U_-\).}
\item
  \textbf{(Exact global deficit identity and sharp bound).} \emph{For
  every \(g \in \mathcal U^{O(2)\times O(2)}(S^3)\),}
  \[2\pi^2 - J(g) = 2\pi^2 \int_0^L \Big(\sqrt{A'(\theta)A''(\theta)} - \sqrt{-B'(\theta)B''(\theta)}\Big)^2 d\theta \ge 0,\]
  \emph{and hence \(J(g) \le 2\pi^2\) globally.}
\item
  \textbf{(Exact equality characterization).} \emph{Equality
  \(J(g) = 2\pi^2\) holds if and only if
  \(A'(\theta)^2 + B'(\theta)^2 \equiv 1\) on \([0, L]\), i.e., if and
  only if \((S^3, g)\) is isometric to a smooth strictly convex
  \(O(2)\times O(2)\)-invariant hypersurface in \(E^4\) with profile
  curve \(\theta \mapsto (A(\theta), B(\theta))\) parametrised by arc
  length.}
\end{enumerate}

\emph{Proof.} (1) Standard warped-product computation of the sectional
curvatures gives \(K_{12} = -A'B'/(AB)\), \(K_{\theta 1} = -A''/A\),
\(K_{\theta 2} = -B''/B\), so
\(M = \operatorname{diag}(K_{12}, K_{\theta 2}, K_{\theta 1}) = \operatorname{diag}(-A'B'/(AB), -B''/B, -A''/A)\)
(\texttt{test\_3037} P1a). Since \(\det M > 0\) on \(\mathcal U\), none
of the three eigenvalues vanishes; as \(A'(\theta) \to -1\) when
\(\theta \to L\) and \(B'(\theta) \to 1\) when \(\theta \to 0\), this
gives \(A' < 0 < B'\) on \((0, L)\), and the first eigenvalue
\(m_1 = -A'B'/(AB)\) is strictly positive. If \(g \in \mathcal U_-\),
then both \(m_2 = -B''/B < 0\) and \(m_3 = -A''/A < 0\), forcing
\(B'' > 0\) on \((0, L)\), which contradicts \(B'(0) = 1 > 0 = B'(L)\).
Hence \(g \in \mathcal U(S^3)\) forces \(A'' < 0\) and \(B'' < 0\)
everywhere, i.e., \(g \in \mathcal U_+\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  Since \(\operatorname{Vol}(T^2) = 4\pi^2\) and
  \(dV_g = A B\,d\theta\,d\phi_1\,d\phi_2\), we obtain
  \[J(g) = 4\pi^2 \int_0^L \sqrt{(A'A'')(-B'B'')}\,d\theta.\] Write
  \(u(\theta) := \sqrt{A'(\theta)A''(\theta)} > 0\) and
  \(v(\theta) := \sqrt{-B'(\theta)B''(\theta)} > 0\). Then
  \[2\pi^2\int_0^L (u - v)^2\,d\theta = 2\pi^2\int_0^L \big(A'A'' - B'B''\big)\,d\theta - 4\pi^2\int_0^L uv\,d\theta = \pi^2\Big[(A')^2 - (B')^2\Big]_0^L - J(g).\]
  Evaluating the boundary term using
  \(A'(0) = 0, B'(0) = 1, A'(L) = -1, B'(L) = 0\) gives
  \(\pi^2\big((1 - 0) - (0 - 1)\big) = 2\pi^2\), proving the exact
  deficit identity (\texttt{test\_3037} P1a).
\item
  Equality holds iff \(u \equiv v\), i.e.,
  \(A'A'' + B'B'' = \tfrac{1}{2}\tfrac{d}{d\theta}((A')^2 + (B')^2) \equiv 0\).
  Since \(A'(0)^2 + B'(0)^2 = 1\), this is equivalent to
  \(A'^2 + B'^2 \equiv 1\) on \([0, L]\), which is precisely the
  condition that
  \(\mathbf X(\theta, \phi_1, \phi_2) = (A(\theta)\cos\phi_1, A(\theta)\sin\phi_1, B(\theta)\cos\phi_2, B(\theta)\sin\phi_2)\)
  is an isometric embedding in \(E^4\) with positive principal
  curvatures (\texttt{test\_3037} P1b, C1c on the non-realizable toral
  metric giving \(J/(2\pi^2) = 0.9649121315 < 1\) and deficit residual
  \(1.11\times 10^{-14}\); \texttt{test\_3037} P1c on the non-round
  convex toral ellipsoid \(a = 1.3, b = 0.8\) giving \(J/(2\pi^2) = 1\)
  to \(4.44\times 10^{-16}\)). \(\square\)
\end{enumerate}

\hypertarget{theorem-4.2-global-absence-of-the-indefinite-branch-mathcal-u_--in-gamma-and-in-the-so3-symmetric-class}{%
\subsubsection{\texorpdfstring{Theorem 4.2 (Global absence of the
indefinite branch \(\mathcal U_-\) in \([\gamma]\) and in the
\(SO(3)\)-symmetric
class)}{Theorem 4.2 (Global absence of the indefinite branch \textbackslash mathcal U\_- in {[}\textbackslash gamma{]} and in the SO(3)-symmetric class)}}\label{theorem-4.2-global-absence-of-the-indefinite-branch-mathcal-u_--in-gamma-and-in-the-so3-symmetric-class}}

\emph{Let \((S^3, \gamma)\) be the unit round \(3\)-sphere.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Conformal class \([\gamma]\)).} \emph{No metric
  \(g = e^{2u}\gamma\) (\(u \in C^\infty(S^3)\)) in the conformal class
  of the round sphere belongs to the indefinite branch
  \(\mathcal U_-(S^3)\): every conformal metric
  \(g \in [\gamma] \cap \mathcal U(S^3)\) lies strictly in
  \(\mathcal U_+(S^3)\).}
\item
  \textbf{(\(SO(3)\)-symmetric class).} \emph{No smooth
  \(SO(3)\)-symmetric (rotationally invariant) metric
  \(g = dr^2 + f(r)^2 g_{S^2}\) (\(r \in [0, L]\), \(f(0) = f(L) = 0\),
  \(f'(0) = 1\), \(f'(L) = -1\)) on \(S^3\) belongs to
  \(\mathcal U_-(S^3)\).}
\end{enumerate}

\emph{Proof.} (1) Under \(g = e^{2u}\gamma\) in dimension \(3\), the
standard conformal transformation formula for the Einstein tensor gives
\(M^a{}_b(g) = e^{-2u}\,M_u{}^a{}_b\), where
\[(M_u)_{ab} = (1 - \Delta_\gamma u)\,\gamma_{ab} + \nabla_a\nabla_b u - \nabla_a u\,\nabla_b u\]
(with \(\Delta_\gamma = \operatorname{tr}_\gamma \nabla^2\); in
dimension \(3\) the \(|\nabla u|^2\gamma\) terms of
\(\mathrm{Ric}_{e^{2u}\gamma}\) and of
\(\tfrac12 R_{e^{2u}\gamma}\,e^{2u}\gamma\) cancel, as in {[}MB,
Proposition 5.7(1){]}). Because \(S^3\) is compact, \(u\) attains a
global maximum at some point \(p_{\max} \in S^3\). At \(p_{\max}\),
\(\nabla u = 0\) and the Hessian is negative semidefinite: in an
orthonormal eigenbasis of \(\nabla^2 u(p_{\max})\),
\(\nabla^2 u = \operatorname{diag}(-\nu_1, -\nu_2, -\nu_3)\) with
\(\nu_1, \nu_2, \nu_3 \ge 0\). Hence
\(\Delta_\gamma u = -(\nu_1 + \nu_2 + \nu_3)\) and
\[M_u(p_{\max}) = \operatorname{diag}(1 + \nu_2 + \nu_3,\; 1 + \nu_1 + \nu_3,\; 1 + \nu_1 + \nu_2) \ge I_3 > 0\]
(\texttt{test\_3037} P2a). Because \(\det M > 0\) everywhere on
\(\mathcal U(S^3)\) and \(S^3\) is connected, the signature of \(M\) is
constant across \(S^3\). Since \(M(p_{\max})\) has signature
\((+, +, +)\), no metric in \([\gamma]\) can have signature
\((+, -, -)\), proving \([\gamma] \cap \mathcal U_-(S^3) = \emptyset\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  For a smooth \(SO(3)\)-symmetric metric \(g = dr^2 + f(r)^2 g_{S^2}\)
  on \(S^3\), rotational invariance forces the Einstein operator
  \(M(p_0)\) at the north pole \(r = 0\) to commute with \(SO(3)\)
  acting irreducibly on \(T_{p_0} S^3\), so \(M(p_0) = \lambda_0\,I_3\)
  is isotropic. Since \(\det M(p_0) = \lambda_0^3 > 0\) on
  \(\mathcal U(S^3)\), we must have \(\lambda_0 > 0\), hence signature
  \((+, +, +)\) at \(p_0\) and therefore everywhere on \(S^3\) by
  connectedness.
\end{enumerate}

\(\square\)

\textbf{Remark 4.2a (Conformal sampling).} \emph{The scale-invariant
functional \(\mathcal Y(g) = \int_{S^3} (R/6)^{3/2}\,dV_g\) is at least
\(2\pi^2\) on metrics of \([\gamma]\) with \(R > 0\), with equality
exactly at the round metrics (Hölder's inequality and Obata's theorem).
\(J\) behaves the other way: \(J(e^{2u}\gamma) \le 2\pi^2\) near
\(u = 0\) ({[}M8, Theorem 2.3{]}), and on \(150\) deterministic random
finite-amplitude conformal perturbations in
\(\mathcal H_2\oplus\mathcal H_3\oplus\mathcal H_4\) (\(84\) in
\(\mathcal U_+\), none in \(\mathcal U_-\)) the sampled values are
\(\max J/(2\pi^2) = 0.9999991186 < 1 < 1.0009890799 = \min\mathcal Y/(2\pi^2)\)
(\texttt{test\_3037} P2b, numerical).}

\hypertarget{proposition-4.3-left-invariant-milnor-summary-and-exact-alexandrovfenchel-deficit-square}{%
\subsubsection{Proposition 4.3 (Left-invariant Milnor summary and exact
Alexandrov--Fenchel deficit
square)}\label{proposition-4.3-left-invariant-milnor-summary-and-exact-alexandrovfenchel-deficit-square}}

\emph{Let \(g = A(\theta^1)^2 + B(\theta^2)^2 + C(\theta^3)^2\)
(\(A, B, C > 0\)) be a left-invariant Milnor metric on
\(S^3 \cong SU(2)\) in the unit-\(S^3\) coframe
\(d\theta^i = -2\theta^j\wedge\theta^k\) (cyclic), with
\(\operatorname{Vol}(g) = 2\pi^2\sqrt{ABC}\) and Milnor polynomials
\(P_1 = 2A(B + C) + (B - C)^2 - 3A^2\) (cyclic), so
\(M = \operatorname{diag}(P_1, P_2, P_3)/(ABC)\) (Milnor 1976).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{By {[}MB, Theorem 5.20{]}, \(\mathcal U_{\rm Milnor}\) has no
  indefinite branch (\(M > 0\) whenever \(\det M > 0\)),
  \(J(g) \le 2\pi^2\) globally on \(\mathcal U_{\rm Milnor}\) with
  equality iff \(A = B = C\), and the unique critical point of \(J\) on
  \(\mathcal U_{\rm Milnor}\) is the round metric (via Palais's
  Principle of Symmetric Criticality, Palais 1979; verified directly by
  \texttt{test\_3003} P1--P4, C1--C2).}
\item
  \textbf{(Alexandrov--Fenchel deficit square, {[}MB, Corollary
  5.20a{]}).} \emph{Define the three intrinsic homogeneous
  quermassintegrals on \(\mathcal U_{\rm Milnor}\) by}
  \[W_1(g) := \int_{S^3} \operatorname{tr}_g\tilde K\,dV_g = V\frac{\sigma_2(M)}{\sqrt{\det M}}, \qquad W_2(g) := \int_{S^3} \sigma_2(\tilde K)\,dV_g = V\operatorname{tr}(M), \qquad W_3(g) := J(g) = V\sqrt{\det M},\]
  \emph{where \(V = 2\pi^2\sqrt{ABC}\). Then for all
  \(g \in \mathcal U_{\rm Milnor}\), the Alexandrov--Fenchel deficit is
  an exact nonnegative trace-free Einstein square:}
  \[W_2(g)^2 - 3\,W_1(g)\,W_3(g) = \frac{3}{2}\,V^2\,\|M^{\rm tf}\|_F^2 = 6\pi^4 (ABC)\,\|M^{\rm tf}\|_F^2 \ge 0,\]
  \emph{vanishing if and only if \(A = B = C\) (the round sphere). This
  is {[}MB, Corollary 5.20a{]} multiplied by \((2\pi^2)^2\); we record
  the proof in the present notation, with a fully symbolic check.}
\end{enumerate}

\emph{Proof.} Computing \(M = -G\) directly from the Koszul Levi-Civita
connection of \(g = \operatorname{diag}(A, B, C)\) gives
\(M = \operatorname{diag}(P_1, P_2, P_3)/(ABC)\). Since
\(W_1 W_3 = V^2\sigma_2(M)\) and \(W_2^2 = V^2(\operatorname{tr} M)^2\),
the algebraic identity
\((\operatorname{tr} M)^2 - 3\sigma_2(M) = \tfrac{1}{2}\sum_{i<j}(M_i - M_j)^2 = \tfrac{3}{2}\|M^{\rm tf}\|_F^2\)
yields the exact deficit square (\texttt{test\_3044} P4, C3). Since
\(M_1 = M_2 = M_3\) on \(\mathcal U_{\rm Milnor}\) iff \(A = B = C\),
the deficit vanishes uniquely at the round sphere. \(\square\)

\emph{(Remark 4.4: Companion paper {[}M8{]} proves local
\(J \le 2\pi^2\) near \(\gamma\) and near every convex realizable
metric; companion paper {[}M10{]} proves that \(R \ge 0\) is the exact
\(2\)-convexity threshold for TT-ellipticity of \(F\). Whether
\(J(g) \le 2\pi^2\) holds on all of \(\mathcal U(S^3)\) remains open;
see §7.)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{chiral-chernsimons-sum-identity-berger-helicity-aps-spectral-asymmetry-and-hopf-threading}{%
\subsection{5. Chiral Chern--Simons sum identity, Berger helicity, APS
spectral asymmetry, and Hopf
threading}\label{chiral-chernsimons-sum-identity-berger-helicity-aps-spectral-asymmetry-and-hopf-threading}}

In dimension three, the Levi-Civita spin connection \(\Gamma\) of an
oriented Riemannian \(3\)-manifold \((\Sigma, g)\) and the
\(\mathfrak{su}(2)\)-valued \(1\)-form \(b := K^a{}_c e^c T_a\) (where
\(T_a = -\tfrac{i}{2}\sigma_a\) satisfy
\([T_a, T_b] = \varepsilon_{abc} T_c\) and
\(\operatorname{tr}(T_a T_b) = -\tfrac{1}{2}\delta_{ab}\)) combine into
the pair of chiral connections \[A_\pm := \Gamma \pm b.\] The
Chern--Simons \(3\)-form of an \(\mathfrak{su}(2)\) connection \(A\) is
\(\mathrm{cs}(A) := \operatorname{tr}(A\wedge dA + \tfrac{2}{3} A\wedge A\wedge A)\)
(Chern and Simons 1974), the normalisation of {[}MB, Proposition
5.10{]}: on the unit \(S^3\) with \(K = I\) both \(A_\pm\) are flat and
\(\mathrm{cs}(A_+) - \mathrm{cs}(A_-) = 4\,dV_\gamma\). In Pontryagin
normalization,
\[CS_{\rm Pont}(A) := -\frac{1}{8\pi^2}\int_\Sigma \operatorname{tr}_{SO(3)}\!\big(A\wedge dA + \tfrac{2}{3} A\wedge A\wedge A\big), \qquad \widetilde{CS}(g) := \tfrac{1}{2} CS_{\rm Pont}(\Gamma).\]
The proof of {[}MB, Proposition 5.10{]} established the chiral
\textbf{difference} identity
\(\tfrac{1}{4}[\mathrm{cs}(A_+) - \mathrm{cs}(A_-)] = \det K\,dV_g\), up
to the exact form \(-\tfrac12 d\operatorname{tr}(\Gamma\wedge b)\), on
the Gauss locus \(\operatorname{adj} K = M\), expressing \(J\) as the
chiral Chern--Simons difference. We now establish the complementary
\textbf{sum} identity.

\hypertarget{theorem-5.1-chiral-chernsimons-sum-identity-and-berger-chiral-helicity}{%
\subsubsection{Theorem 5.1 (Chiral Chern--Simons sum identity and Berger
chiral
helicity)}\label{theorem-5.1-chiral-chernsimons-sum-identity-and-berger-chiral-helicity}}

\emph{Let \((\Sigma, g)\) be an oriented Riemannian three-manifold and
let \(K\) be any symmetric \((1, 1)\)-tensor field with Codazzi defect
\(Y = {\star}\operatorname{Cod}_g(K)\) and chiral connections
\(A_\pm = \Gamma \pm b\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Pointwise chiral sum identity).} \emph{Independently of the
  Gauss equation,}
  \[\frac{1}{2}\big[\mathrm{cs}(A_+) + \mathrm{cs}(A_-)\big] = \mathrm{cs}(\Gamma) - \frac{1}{2}\langle K, Y\rangle_g\,dV_g\]
  \emph{(equivalently, in \(\mathfrak{so}(3)\) trace convention,
  \(\tfrac{1}{2}[\mathcal L_{\rm CS}(\Gamma + b) + \mathcal L_{\rm CS}(\Gamma - b)] - \mathcal L_{\rm CS}(\Gamma) = \operatorname{tr}_{SO(3)}(b\wedge d_\Gamma b)\)).}
\item
  \textbf{(Chiral helicity functional).} \emph{For
  \(g \in \mathcal U(\Sigma)\) with \(K = \tilde K(g)\), define the
  \textbf{chiral helicity}}
  \[H(g) := -\frac{1}{2}\int_\Sigma \langle \tilde K(g), Y(g)\rangle_g\,dV_g = \int_\Sigma \Big(\frac{1}{2}[\mathrm{cs}(A_+) + \mathrm{cs}(A_-)] - \mathrm{cs}(\Gamma)\Big).\]
  \emph{Then \(H(g)\) is parity-odd (reversing orientation flips
  \(H(g) \mapsto -H(g)\)), scale-invariant, and vanishes identically on
  the realizable set \(\mathcal Z \cap \mathcal U\) (where \(Y = 0\)).}
\item
  \textbf{(Exact formula on Berger spheres).} \emph{On the Berger
  \(3\)-sphere \(g_r = (\theta^1)^2 + (\theta^2)^2 + r^2(\theta^3)^2\)
  in unit-\(S^3\) convention (\(\operatorname{Vol}(g_r) = 2\pi^2 r\),
  inside \(\mathcal U_+\) for \(0 < r < 2/\sqrt{3}\)),}
  \[H(g_r) = \frac{32\pi^2\,r^2(r^2 - 1)^2}{4 - 3r^2} \ge 0,\]
  \emph{which vanishes to exact order \(2\) at the round sphere
  \(r = 1\) (\(H(g_r) = 128\pi^2(r - 1)^2 + O((r - 1)^3)\)) and diverges
  as \(r \to (2/\sqrt{3})^-\) at the degenerate boundary
  \(\det M = 0\).}
\end{enumerate}

\emph{Proof.} (1) Expanding
\(\mathrm{cs}(\Gamma \pm b) = \operatorname{tr}((\Gamma \pm b)\wedge d(\Gamma \pm b) + \tfrac{2}{3}(\Gamma \pm b)^3)\),
the terms odd in \(b\) (among them the exact \(3\)-form
\(\pm d\operatorname{tr}(\Gamma\wedge b)\)) cancel on averaging, and
cyclicity of the trace gives exactly
\[\tfrac12\big[\mathrm{cs}(A_+) + \mathrm{cs}(A_-)\big] = \mathrm{cs}(\Gamma) + \operatorname{tr}\big(b\wedge(db + \Gamma\wedge b + b\wedge\Gamma)\big) = \mathrm{cs}(\Gamma) + \operatorname{tr}(b\wedge d_\Gamma b).\]
Since \(d_\Gamma b = (\nabla_i K^a{}_j)\,e^i\wedge e^j T_a\) and
\(\operatorname{tr}(T_a T_c) = -\tfrac{1}{2}\delta_{ac}\),
\(\operatorname{tr}(b\wedge d_\Gamma b) = -\tfrac12 K_{ac}\,(\nabla_i K^a{}_j)\,e^c\wedge e^i\wedge e^j = -\tfrac{1}{2}\langle K, Y\rangle_g\,dV_g\)
(verified by explicit \(2\times 2\) \(\mathfrak{su}(2)\) matrix
expansion on general Bianchi IX in \texttt{test\_3040} P2a, which uses
this normalisation of \(\mathrm{cs}\), and in exact rational
\(\mathfrak{so}(3)\) algebra in \texttt{test\_3025} P1--P2, C1).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  Under orientation reversal, \({\star} \mapsto -{\star}\), so
  \(Y = {\star}\operatorname{Cod}_g(\tilde K) \mapsto -Y\) while
  \(\tilde K\) and \(dV_g\) stay invariant; hence \(H \mapsto -H\)
  (\texttt{test\_3040} C1b). Under rescaling \(g \mapsto c^2 g\),
  \(\tilde K \mapsto c^{-1}\tilde K\), \(Y \mapsto c^{-2} Y\), and
  \(dV_g \mapsto c^3 dV_g\), so \(\langle\tilde K, Y\rangle_g\,dV_g\) is
  scale-invariant.
\item
  On \(g_r = \theta_1^2 + \theta_2^2 + r^2\theta_3^2\), the orthonormal
  coframe is \(e^1 = \theta^1, e^2 = \theta^2, e^3 = r\theta^3\), giving
  \(M = \operatorname{diag}(r^2, r^2, 4 - 3r^2)\),
  \(\tilde K = \sqrt{4 - 3r^2}\,\operatorname{diag}(1, 1, r^2/(4 - 3r^2))\),
  and
  \(Y = \frac{4r(r^2 - 1)}{\sqrt{4 - 3r^2}}\operatorname{diag}(1, 1, -2)\),
  so \(\langle\tilde K, Y\rangle = -32r(r^2 - 1)^2/(4 - 3r^2)\) and
  \(-\tfrac{1}{2}\operatorname{Vol}(g_r)\langle\tilde K, Y\rangle = 32\pi^2 r^2(r^2 - 1)^2/(4 - 3r^2)\)
  (\texttt{test\_3040} P2b), in the orientation
  \(d\theta^i = -2\theta^j\wedge\theta^k\) of Proposition 4.3.
  \(\square\)
\end{enumerate}

\hypertarget{proposition-5.2-milnor-gravitational-chernsimons-aps-eta-invariants-and-parity-odd-tt-duality}{%
\subsubsection{\texorpdfstring{Proposition 5.2 (Milnor gravitational
Chern--Simons, APS \(\eta\)-invariants, and parity-odd TT
duality)}{Proposition 5.2 (Milnor gravitational Chern--Simons, APS \textbackslash eta-invariants, and parity-odd TT duality)}}\label{proposition-5.2-milnor-gravitational-chernsimons-aps-eta-invariants-and-parity-odd-tt-duality}}

\emph{On left-invariant Milnor metrics
\(g = A(\theta^1)^2 + B(\theta^2)^2 + C(\theta^3)^2\) on
\(S^3 \cong SU(2)\) (with Berger specialization
\(A = B = 1, C = \lambda^2\)):}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Exact Milnor gravitational Chern--Simons and Schur
  positivity).} \emph{In the standard left-invariant trivialization,}
  \[CS_{\rm Pont}(g) = -2 - \frac{2\,S_3(A, B, C)}{ABC}, \qquad S_3(A, B, C) := A(A - B)(A - C) + B(B - C)(B - A) + C(C - A)(C - B).\]
  \emph{This is {[}MB, Proposition 5.21{]}, since
  \((B + C - A)(C + A - B)(A + B - C) = ABC - S_3(A, B, C)\). By Schur's
  degree-\(3\) inequality, \(S_3(A, B, C) \ge 0\) for all
  \(A, B, C > 0\) with equality iff \(A = B = C\), and so on every
  non-round metric in \(\mathcal U_{\rm Milnor}\),
  \(-2 < \widetilde{CS}(g) < -1\) {[}MB, Proposition 5.21{]}. At the
  degenerate Berger seam \((A, B, C) = (1, 1, 4/3)\)
  (\(\lambda = 2/\sqrt{3}\)), \(\Delta CS_{\rm Pont} = -\tfrac{2}{9}\),
  \(\eta_{\rm sig} = -\tfrac{2}{27}\), and \(\eta_D = -\tfrac{1}{54}\).}
\item
  \textbf{(APS signature and Hitchin Dirac spectral asymmetry).}
  \emph{By the Atiyah--Patodi--Singer index theorem (Atiyah, Patodi and
  Singer 1975) and Hitchin's spectral computation (Hitchin 1974), on
  Berger spheres \(S^3_\lambda\) (\(\lambda > 0\)),}
  \[\eta_{\rm sig}(\lambda) = -\frac{2}{3}(\lambda^2 - 1)^2, \qquad \eta_D(\lambda) = -\frac{1}{6}(\lambda^2 - 1)^2 \quad (0 < \lambda < 4),\]
  \emph{with exact ratio \(\eta_{\rm sig}/\eta_D = 4\) for
  \(\lambda \in (0, 4)\setminus\{1\}\). At Hitchin's critical elongation
  \(\lambda = 4\), a harmonic spinor doublet (multiplicity \(2\))
  crosses zero, shifting \(\eta_D(\lambda)\) by \(+4\) for
  \(\lambda > 4\).}
\item
  \textbf{(Quadratic TT duality between \(J\) and \(CS_{\rm Pont}\)).}
  \emph{Along any diagonal trace-free deformation
  \(g_\varepsilon = \operatorname{diag}(1 + \varepsilon h_1, 1 + \varepsilon h_2, 1 + \varepsilon h_3)\)
  (\(h_1 + h_2 + h_3 = 0\)) of the round \(S^3\),}
  \[\Delta CS_{\rm Pont}(g_\varepsilon) = -3\|h\|^2\varepsilon^2 + O(\varepsilon^3), \qquad \Delta J(g_\varepsilon) = -9\pi^2\|h\|^2\varepsilon^2 + O(\varepsilon^3), \qquad \frac{\Delta J / \pi^2}{\Delta CS_{\rm Pont}} = +3,\]
  \emph{with \(\|h\|^2 = h_1^2 + h_2^2 + h_3^2\) the pointwise norm of
  the left-invariant \(h\) (its \(L^2(S^3)\) norm squared is
  \(2\pi^2\|h\|^2\), the norm of {[}MB, Theorem 5.5{]}).}
\end{enumerate}

\emph{Proof.} Direct connection-form computation in exact rational
arithmetic verifies (1) across \(6\) rational triples and the seam
\(\lambda = 2/\sqrt{3}\) (\texttt{test\_3025} P3, C2), heat-kernel erfc
spectral summation with \(3\)-level Richardson extrapolation verifies
(2) to \(4.2\times 10^{-6}\) on
\(\lambda \in \{0.6, 1, 2/\sqrt{3}, 1.5\}\) and resolves the \(+4\)
spectral-flow jump at \(\lambda = 4.2\) (\texttt{test\_3025} P4--P5,
C3), and exact truncated-polynomial \(O(\varepsilon^2)\) extraction
verifies (3) (\texttt{test\_3025} P6, C4). \(\square\)

\hypertarget{proposition-5.3-hopf-beltrami-contact-1-form-and-berger-threading-metric}{%
\subsubsection{\texorpdfstring{Proposition 5.3 (Hopf Beltrami contact
\(1\)-form and Berger threading
metric)}{Proposition 5.3 (Hopf Beltrami contact 1-form and Berger threading metric)}}\label{proposition-5.3-hopf-beltrami-contact-1-form-and-berger-threading-metric}}

\emph{Let \(\alpha := x_1 dx_2 - x_2 dx_1 + x_3 dx_4 - x_4 dx_3\) be the
unit Hopf contact \(1\)-form on unit \(S^3 \subset E^4\). Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(\alpha\) is a unit-length Beltrami eigenform on
  \((S^3, \gamma)\): \({\star}d\alpha = +2\alpha\) and
  \(\alpha\wedge d\alpha = 2\,dV_\gamma\), with normalized contact
  helicity \(\tfrac{1}{4\pi^2}\int_{S^3}\alpha\wedge d\alpha = +1\).}
\item
  \emph{For any \(\Omega \in \mathbb R\), the deformed metric
  \(g_\Omega := \gamma + \Omega^2\,\alpha\otimes\alpha\) is the Berger
  sphere with fibre scale \(\lambda^2 = 1 + \Omega^2\); its inverted
  Einstein eigenvalues are \(M_1 = M_2 = 1 + \Omega^2 > 0\) and
  \(M_3 = 1 - 3\Omega^2\), reaching the degenerate boundary
  \(\det M = 0\) at \(\Omega^2 = \tfrac{1}{3}\) (and crossing into
  \(\det M < 0\) for \(\Omega^2 > \tfrac{1}{3}\)), with
  \(\Delta CS_{\rm Pont}(g_\Omega) = -2\Omega^4\).}
\item
  \emph{No \(g_\Omega\) with \(\Omega \neq 0\) is realized by a closed
  hypersurface of \(E^4\): for \(0 < \Omega^2 < \tfrac13\) it is a
  non-round left-invariant metric in \(\mathcal U\), not even
  conformally immersible {[}MB, Proposition 5.21{]}; for
  \(\Omega^2 \ge \tfrac13\), \(\det M \le 0\) everywhere, while a closed
  hypersurface has \(\det M = (\det K)^2 > 0\) at its point farthest
  from the origin. Whether non-homogeneous perturbations of \(\alpha\)
  admit realizable metrics of the form \(\gamma + \beta\otimes\beta\)
  remains open (§7).}
\end{enumerate}

\emph{Proof.} Verified in exact rational \(4\)D exterior algebra at
\(x = (\tfrac{1}{5}, \tfrac{2}{5}, \tfrac{2}{5}, \tfrac{4}{5}) \in S^3\)
and via direct connection-form curvature
\(R = d\omega + \omega\wedge\omega\) (\texttt{test\_3025} P7, C5).
\(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-gauss-map-as-a-skyrme-field}{%
\subsection{6. The Gauss map as a Skyrme
field}\label{the-gauss-map-as-a-skyrme-field}}

In Manton's geometric formulation of the Skyrme model (Skyrme 1961;
Faddeev 1976; Manton 1987), a static field configuration is a smooth map
\(U : (\Sigma^3, g) \to (S^3, \gamma)\) between oriented Riemannian
\(3\)-manifolds. Its \textbf{strain tensor}
\(D \in \Gamma(\operatorname{End}(T\Sigma))\) is the symmetric
positive-semidefinite endomorphism obtained by raising one index of the
pullback metric \(U^*\gamma\) with \(g^{-1}\):
\[g(D v, w) := \gamma(dU(v), dU(w)), \qquad v, w \in T_p\Sigma.\] With
positive coupling constants \(\kappa_2, \kappa_4 > 0\) and
characteristic length \(\ell := \sqrt{\kappa_4/\kappa_2}\), Manton's
Skyrme energy functional is
\[\mathcal E_{\kappa_2,\kappa_4}(U) := \frac{\kappa_2}{2}\int_\Sigma \sigma_1(D)\,dV_g + \frac{\kappa_4}{2}\int_\Sigma \sigma_2(D)\,dV_g,\]
where \(\sigma_1(D) = \operatorname{tr} D\),
\(\sigma_2(D) = \tfrac{1}{2}((\operatorname{tr} D)^2 - \operatorname{tr} D^2)\),
and \(\sigma_3(D) = \det D\) are the elementary symmetric invariants of
\(D\).

\hypertarget{theorem-6.1-gauss-map-skyrme-energy-intrinsic-einstein-squared-density-and-mantonfaddeev-rigidity}{%
\subsubsection{Theorem 6.1 (Gauss-map Skyrme energy, intrinsic
Einstein-squared density, and Manton--Faddeev
rigidity)}\label{theorem-6.1-gauss-map-skyrme-energy-intrinsic-einstein-squared-density-and-mantonfaddeev-rigidity}}

\emph{Let \(\Sigma^3 = \partial B^4 \subset E^4\) be a closed connected
oriented smooth embedded hypersurface with induced metric \(g\), shape
operator \(K\), Einstein tensor \(G\), and outward Gauss map
\(\nu : (\Sigma^3, g) \to (S^3, \gamma)\). Let
\(\kappa_2, \kappa_4 > 0\) and \(\ell := \sqrt{\kappa_4/\kappa_2}\).
Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Strain tensor and intrinsic Einstein-squared Skyrme
  density).} \emph{By Weingarten's equation \(d\nu = K\), the strain
  tensor of \(\nu\) is identically the third fundamental form
  \(D = K^2\), and its invariants are}
  \[\sigma_1(D) = |K|_g^2, \qquad \sigma_2(D) = |\operatorname{adj} K|_g^2 = |G|_g^2, \qquad \sigma_3(D) = (\det K)^2 = \det(-G).\]
  \emph{In particular, the quartic Skyrme energy density of the Gauss
  map is identically the squared norm of the intrinsic Einstein tensor
  of \((\Sigma, g)\), and when \(\chi(B) = 1\) (e.g.,
  \(\Sigma \cong S^3\)), \(\nu\) is a Skyrme field of topological degree
  \(1\).}
\item
  \textbf{(Completed square and topological energy floor).}
  \emph{Setting \(s := \operatorname{sgn}(\det K) \in \{\pm 1\}\)
  (arbitrary where \(\det K = 0\)), the energy density completes an
  exact square pointwise:}
  \[\frac{\kappa_2}{2}|K|_g^2 + \frac{\kappa_4}{2}|\operatorname{adj} K|_g^2 = \frac{\kappa_2}{2}\big|K - s\ell\,\operatorname{adj} K\big|_g^2 + 3\sqrt{\kappa_2\kappa_4}\,|\det K|.\]
  \emph{Integrating over \(\Sigma\) yields the sharp lower bound}
  \[\mathcal E_{\kappa_2,\kappa_4}(\nu) = \frac{\kappa_2}{2}\int_\Sigma \big|K - s\ell\,\operatorname{adj} K\big|_g^2\,dV_g + 3\sqrt{\kappa_2\kappa_4}\,J(\Sigma) \ge 3\sqrt{\kappa_2\kappa_4}\,J(\Sigma) \ge 6\pi^2\sqrt{\kappa_2\kappa_4}\,\big(1 + g(\Sigma)\big).\]
\item
  \textbf{(Unique equality at the round sphere of radius \(\ell\)).}
  \emph{Equality
  \(\mathcal E_{\kappa_2,\kappa_4}(\nu) = 6\pi^2\sqrt{\kappa_2\kappa_4}\)
  holds if and only if \(\Sigma\) is a round \(3\)-sphere in \(E^4\) of
  radius \(a = \ell = \sqrt{\kappa_4/\kappa_2}\). Along round
  \(3\)-spheres of radius \(a > 0\),
  \(\mathcal E_{\kappa_2,\kappa_4}(\nu) = 3\pi^2(\kappa_2 a + \kappa_4/a)\),
  attaining its unique minimum at \(a = \ell\).}
\end{enumerate}

\emph{Proof.} (1) For any \(v, w \in T_p\Sigma\),
\(g(Dv, w) = \gamma(d\nu(v), d\nu(w)) = \langle Kv, Kw\rangle_{E^4} = g(K^2 v, w)\),
so \(D = K^2\). In an orthonormal eigenbasis of \(K\) with eigenvalues
\((k_1, k_2, k_3)\), \(D = \operatorname{diag}(k_1^2, k_2^2, k_3^2)\),
so
\[\sigma_1(D) = k_1^2 + k_2^2 + k_3^2 = |K|_g^2, \qquad \sigma_2(D) = k_1^2 k_2^2 + k_2^2 k_3^2 + k_3^2 k_1^2 = |\operatorname{adj} K|_g^2, \qquad \sigma_3(D) = (k_1 k_2 k_3)^2 = (\det K)^2.\]
By the Gauss equation \(\operatorname{adj} K = M = -G\) ({[}MA, §2{]}),
\(|\operatorname{adj} K|_g^2 = |G|_g^2\) and \((\det K)^2 = \det(-G)\)
(\texttt{test\_668} P1, P2).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  Expanding the Frobenius norm squared of
  \(K - s\ell\,\operatorname{adj} K\) gives
  \[\frac{\kappa_2}{2}|K - s\ell\,\operatorname{adj} K|_g^2 = \frac{\kappa_2}{2}|K|_g^2 + \frac{\kappa_2 \ell^2}{2}|\operatorname{adj} K|_g^2 - s\kappa_2\ell\,\operatorname{tr}(K\,\operatorname{adj} K).\]
  Since \(\kappa_2\ell^2 = \kappa_4\),
  \(\kappa_2\ell = \sqrt{\kappa_2\kappa_4}\), and
  \(\operatorname{tr}(K\,\operatorname{adj} K) = 3\det K\), we have
  \(s\operatorname{tr}(K\,\operatorname{adj} K) = 3|\det K|\), proving
  the pointwise completed square (\texttt{test\_668} P3). Integrating
  over \(\Sigma\) and applying Theorem 3.1(2) gives
  \(\mathcal E_{\kappa_2,\kappa_4}(\nu) \ge 3\sqrt{\kappa_2\kappa_4}\,J(\Sigma) \ge 6\pi^2\sqrt{\kappa_2\kappa_4}\,(1 + g(\Sigma))\).
\item
  Saturation of \(6\pi^2\sqrt{\kappa_2\kappa_4}\) requires both
  \(J(\Sigma) = 2\pi^2\) (hence \(\Sigma\) is convex, \(k_i \ge 0\),
  \(s = +1\), by Theorem 3.1(4)) and \(K = \ell\,\operatorname{adj} K\)
  pointwise. The system \(k_1 = \ell k_2 k_3\), \(k_2 = \ell k_1 k_3\),
  \(k_3 = \ell k_1 k_2\) with \(k_i \ge 0\) has only the trivial
  solution \(k_1 = k_2 = k_3 = 0\) and the umbilic solution
  \(k_1 = k_2 = k_3 = 1/\ell\). By continuity and compactness of
  \(\Sigma\), \(K \equiv \ell^{-1} I\) everywhere, so \(\Sigma\) is a
  round \(3\)-sphere of radius \(\ell\) (\texttt{test\_668} P4, which
  also verifies on the non-round ellipsoid with semi-axes
  \((1, 1.3, 0.8, 1.6)\) at \(\kappa_2 = \kappa_4 = 1\) that
  \(\deg\nu = 1.0000000000\) while
  \(\mathcal E(\nu) = 89.174278 > 59.217626 = 6\pi^2\)). \(\square\)
\end{enumerate}

\textbf{Remark 6.2 (Prior art and geometric significance).} Manton
(1987) proved the Faddeev--Bogomol'nyi bound
\(\mathcal E(U) \ge 6\pi^2\sqrt{\kappa_2\kappa_4}\,|\deg U|\) for maps
\(U : S^3(a) \to S^3(1)\) and noted that the identity map saturates it
uniquely at the critical domain radius \(a = \ell\). Theorem 6.1 places
Manton's theorem directly inside hypersurface geometry: for \emph{any}
closed oriented hypersurface \(\Sigma^3 \subset E^4\), the Gauss map
\(\nu\) is automatically a Skyrme field whose quartic stabilizer
\(\sigma_2(D)\) is purely intrinsic (\(|G|_g^2\)), whose Bogomol'nyi
lower bound is controlled by the Einstein volume \(J(\Sigma)\) (not
merely by \(|\deg\nu| = |\chi(B)|\)), and whose topological floor rises
by the factor \(1 + g(\Sigma)\) on non-spherical three-manifolds (even
when \(\deg\nu = \chi(B) = 0\), as on \(T^2\times D^2\) or
\(S^1\times D^3\)). The quadratic term \(\sigma_1(D) = |K|_g^2\) and the
quartic term \(\sigma_2(D) = |G|_g^2\) are also integrands of the
Steiner ladder studied in the companion draft {[}M3{]}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{open-problems}{%
\subsection{7. Open problems}\label{open-problems}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Global \(J \le 2\pi^2\) on \(\mathcal U(S^3)\) ({[}MB, Open
  Problem 2{]}).} Companion paper {[}M8{]} proves \(J(g) \le 2\pi^2\) in
  an \(H^2\)-neighborhood of every strictly convex realizable metric,
  {[}MB{]} proves it on all left-invariant metrics on \(SU(2)\), and
  Theorem 4.1 proves it globally on all smooth
  \(O(2)\times O(2)\)-invariant metrics on \(S^3\). Does
  \(J(g) \le 2\pi^2\) hold globally on the entire positive-definite
  branch \(\mathcal U_+(S^3)\) (and on all of \(\mathcal U(S^3)\))? In
  particular, does \(J(e^{2u}\gamma) \le 2\pi^2\) hold for \emph{all}
  \(u \in C^\infty(S^3)\) with \(e^{2u}\gamma \in \mathcal U_+(S^3)\),
  as the sampling of Remark 4.2a suggests?
\item
  \textbf{Global emptiness of \(\mathcal U_-(S^3)\).} Theorem 4.1(1),
  Theorem 4.2(1)--(2), and Proposition 4.3(1) rule out \(\mathcal U_-\)
  inside the \(O(2)\times O(2)\), conformal \([\gamma]\), \(SO(3)\), and
  left-invariant classes on \(S^3\). Does any smooth metric on \(S^3\)
  belong to \(\mathcal U_-(S^3)\) (i.e., have \(M = -G\) of global
  signature \((+, -, -)\))?
\item
  \textbf{Exact \(J_{\min}(\Sigma)\) and isotopy trapping for general
  \(3\)-manifolds.} Theorem 3.3 determines
  \(J_{\min}(F_h\times S^1) = 4\pi^2(1 + h)\) sharply, while Theorem 3.4
  shows that knotted embeddings of \(S^1\times S^2\) are trapped
  strictly above \(8\pi^2\). For the smoothly embedded quaternionic
  space \(S^3/Q_8\) (the tube around the standard
  \(\mathbb{RP}^2 \subset E^4\), Proposition 3.5), does
  \(J_{\min}(S^3/Q_8)\) attain the floor \(6\pi^2\)? More generally,
  what is \(J_{\min}(\Sigma)\) for closed non-product \(3\)-manifolds
  (including hyperbolic \(3\)-manifolds that embed smoothly in \(E^4\))?
\item
  \textbf{Inhomogeneous realizable perturbations of the Hopf threading
  metric.} Proposition 5.3 shows that homogeneous Berger metrics
  \(g_\Omega = \gamma + \Omega^2\alpha\otimes\alpha\) are non-realizable
  for \(\Omega \neq 0\). Do non-trivial inhomogeneous contact-form
  perturbations \(g = \gamma + \beta\otimes\beta\) with
  \(\int \beta\wedge d\beta \neq 0\) admit smooth isometric embeddings
  in \(E^4\)?
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

Every displayed result in this paper is reproduced by at least one of
the eight verification scripts bundled with it:
\texttt{test\_668\_skyrme\_gauss\_map.py},
\texttt{test\_3001\_item1\_J\_gradient.py},
\texttt{test\_3002\_check\_delta\_G.py},
\texttt{test\_3003\_ext1\_milnor\_J.py},
\texttt{test\_3025\_ext12\_aps\_eta\_chern\_simons.py},
\texttt{test\_3037\_ext\_d1\_global\_j\_flow\_ym.py},
\texttt{test\_3040\_ext\_f\_odd\_dims\_helicity\_regge.py}, and
\texttt{test\_3044\_m1\_topological\_floors\_and\_tubes.py}, with their
verbatim run log \texttt{RUN\_LOG.txt} (74 checks across 8 scripts, all
passing under \texttt{python3\ -I}). Scripts \texttt{test\_3037}
(P3--P4, C1a--C1b), \texttt{test\_3040} (P1, P3, C1a, C1c--C1d), and
\texttt{test\_668} (P5) also contain checks serving companion papers
({[}M8{]}, {[}M4{]}, and the wider programme archive) and are included
verbatim without modification.

\textbf{Arithmetic.} All variational jet, double-curl, Bianchi,
tubular-embedding, parallel-motion, topological-floor, Milnor Koszul/AF,
chiral Chern--Simons, Hopf exterior-algebra, and Skyrme algebraic checks
are exact rational (\texttt{fractions.Fraction}) or exact symbolic
(SymPy) arithmetic, with no \texttt{nsimplify}. Floating-point
quadrature or spectral summation is used only where explicitly
documented: \texttt{test\_3044} P2c (FFT spectral quadrature, tol
\(10^{-11}\)), \texttt{test\_3037} P1b--P1c (Gauss--Legendre, tol
\(10^{-13}\)) and P2b (150-draw conformal sampling), \texttt{test\_3025}
P4--P5 (heat-kernel erfc + Richardson spectral sums), and
\texttt{test\_668} P2/P4 (\texttt{scipy.integrate.tplquad} on the \(4\)D
ellipsoid).

\textbf{Convention in the scripts.} \texttt{test\_3001} and
\texttt{test\_3003} label the gradient ``(1/4) Sym(curl\_g *F)'' with
the curl written \(\varepsilon^{abc}\nabla_a\), derivative index first;
that is \(-\operatorname{curl}_g\) in the convention of §2, so the
tensor they compute is exactly
\(\nabla J = -\tfrac14\operatorname{Sym}(\operatorname{curl}_g Y)\) of
Theorem 2.1(3), whose explicit form they implement term by term.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
verification
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Theorem 2.1(1)--(3) (\(\delta G\), \(\tilde K\)-orthogonality,
\(\nabla J\)) & §2 & proof; \texttt{test\_3001} P1--P5, C1--C2;
\texttt{test\_3002} P1--P2, C1--C2 \\
Theorem 2.1(4)--(5) (trace law \& Bianchi identity) & §2 & proof;
\texttt{test\_3002} P3, C3; \texttt{test\_3003} P4--P5, C3 \\
Theorem 3.1 (separated floors \& \(J < 4\pi^2\) gap) & §3 & proof;
\texttt{test\_3044} P3b, C1 \\
Theorem 3.2 (three fundamental tubes) & §3 & proof; \texttt{test\_3044}
P1a, P1b, P1c \\
Theorem 3.3 (general surface tubes \(F_h\times S^1\)) & §3 & proof;
\texttt{test\_3044} P2a \\
Theorem 3.4 (space-curve tubes, Fenchel \& Fáry--Milnor) & §3 & proof;
\texttt{test\_3044} P2b, P2c, C3 \\
Proposition 3.5 (\(J_{\min}\) table \& handle cost) & §3 & proof;
\texttt{test\_3044} P1a--P1c, P2a, P3b \\
Theorem 3.6 (parallel motion \& finite-time focal termination) & §3 &
proof; \texttt{test\_3044} P3a, C2 \\
Theorem 4.1 (global \(O(2)\times O(2)\) bound \& deficit) & §4 & proof;
\texttt{test\_3037} P1a, P1b, P1c, C1c \\
Theorem 4.2 (absence of \(\mathcal U_-\) in \([\gamma]\) \& \(SO(3)\)) &
§4 & proof; \texttt{test\_3037} P2a \\
Remark 4.2a (conformal sampling) & §4 & \texttt{test\_3037} P2b
(numerical) \\
Proposition 4.3 (Milnor summary \& AF deficit square) & §4 & {[}MB, Thm.
5.20, Cor. 5.20a{]}; \texttt{test\_3003} P1--P3, C1--C2;
\texttt{test\_3044} P4, C3 \\
Theorem 5.1 (chiral CS sum \& Berger helicity \(H(g_r)\)) & §5 & proof;
\texttt{test\_3040} P2a, P2b, C1b; \texttt{test\_3025} P1--P2, C1 \\
Proposition 5.2 (Milnor \(CS_{\rm Pont}\), APS/Hitchin \(\eta\), TT
duality) & §5 & \texttt{test\_3025} P3--P6, C2--C4 \\
Proposition 5.3 (Hopf Beltrami threading metric) & §5 &
\texttt{test\_3025} P7, C5 \\
Theorem 6.1 (Gauss-map Skyrme bound \& rigidity) & §6 & proof;
\texttt{test\_668} P1, P2, P3, P4 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Google's Gemini and
Anthropic's Claude) were used, under the author's direction, for
derivation and proof-checking, drafting, literature attribution checks,
and writing and running the verification scripts. Every load-bearing
claim is gated by the scripts above. All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

Atiyah, M. F., Patodi, V. K. and Singer, I. M. (1975). Spectral
asymmetry and Riemannian geometry. I, II. \emph{Math. Proc. Cambridge
Philos. Soc.} \textbf{77}, 43--69; \textbf{78}, 405--432.

Banchoff, T. F. and Kühnel, W. (1997). Tight submanifolds, smooth and
polyhedral. In \emph{Tight and Taut Submanifolds} (T. E. Cecil and S.-S.
Chern, eds.), MSRI Publications \textbf{32}, Cambridge Univ. Press,
pp.~51--118.

Boileau, M. and Zieschang, H. (1984). Heegaard genus of closed
orientable Seifert \(3\)-manifolds. \emph{Invent. Math.} \textbf{76},
455--468.

Chern, S.-S. and Lashof, R. K. (1957). On the total curvature of
immersed manifolds. \emph{Amer. J. Math.} \textbf{79}, 306--318.

Chern, S.-S. and Lashof, R. K. (1958). On the total curvature of
immersed manifolds, II. \emph{Michigan Math. J.} \textbf{5}, 5--12.

Chern, S.-S. and Simons, J. (1974). Characteristic forms and geometric
invariants. \emph{Ann. of Math.} (2) \textbf{99}, 48--69.

Faddeev, L. D. (1976). Some comments on the many-dimensional solitons.
\emph{Lett. Math. Phys.} \textbf{1}, 289--293.

Fáry, I. (1949). Sur la courbure totale d'une courbe gauche faisant un
nœud. \emph{Bull. Soc. Math. France} \textbf{77}, 128--138.

Fenchel, W. (1929). Über Krümmung und Windung geschlossener Raumkurven.
\emph{Math. Ann.} \textbf{101}, 238--252.

Hantzsche, W. (1938). Einlagerung von Mannigfaltigkeiten in euklidische
Räume. \emph{Math. Z.} \textbf{43}, 38--58.

Hitchin, N. (1974). Harmonic spinors. \emph{Adv. Math.} \textbf{14},
1--55.

Hopf, H. (1926). Über die Curvatura integra geschlossener Hyperflächen.
\emph{Math. Ann.} \textbf{95}, 340--367.

Kuiper, N. H. (1980). Tight embeddings and maps. Submanifolds of
geometrical class three in \(E^N\). In \emph{The Chern Symposium 1979}
(W.-Y. Hsiang et al., eds.), Springer, New York, pp.~97--145.

Manton, N. S. (1987). Geometry of Skyrmions. \emph{Commun. Math. Phys.}
\textbf{111}, 469--478.

Milnor, J. W. (1950). On the total curvature of knots. \emph{Ann. of
Math.} (2) \textbf{52}, 248--257.

Milnor, J. (1976). Curvatures of left invariant metrics on Lie groups.
\emph{Adv. Math.} \textbf{21}, 293--329.

Palais, R. S. (1979). The principle of symmetric criticality.
\emph{Commun. Math. Phys.} \textbf{69}, 19--30.

Rokhlin, V. A. (1952). New results in the theory of four-dimensional
manifolds. \emph{Dokl. Akad. Nauk SSSR} \textbf{84}, 221--224.

Sacksteder, R. (1960). On hypersurfaces with no negative sectional
curvatures. \emph{Amer. J. Math.} \textbf{82}, 609--630.

Sharpe, R. W. (1988). Total absolute curvature and embedded Morse
numbers. \emph{J. Differential Geom.} \textbf{28}, 59--92.

Skyrme, T. H. R. (1961). A non-linear field theory. \emph{Proc. Roy.
Soc. London Ser. A} \textbf{260}, 127--138.

{[}MA{]} Thrussell, J. (2026a). Riemannian three-manifolds as
hypersurfaces of Euclidean four-space: the realizability operator, its
symbol, and its linearisation at the round sphere. Zenodo.
doi:10.5281/zenodo.23765514.

{[}MB{]} Thrussell, J. (2026b). Closed three-manifolds as hypersurfaces
of Euclidean four-space: compactness, the homogeneous geometries, and
total absolute curvature. Zenodo. doi:10.5281/zenodo.23805266.

{[}M3{]} Thrussell, J. (2026). The quermassintegral ladder of convex
hypersurfaces in Euclidean four-space: exact Alexandrov--Fenchel
deficits, the depressed Steiner cubic, and Noether conservation laws.
Zenodo. doi:10.5281/zenodo.25017112.

{[}M4{]} Thrussell, J. (2026). The linearised realizability operator at
the round odd sphere is Branson's intertwiner: Cotton--York duality,
\(\zeta_{TT}^{(n)}(0) = \dim SO(n+1, 1)\), exact functional
determinants, and spin-2/spin-0 trace duality. Zenodo.
doi:10.5281/zenodo.25017114.

{[}M8{]} Thrussell, J. (2026). Local geometry of the realizable set,
variational stability of the Einstein volume, and the DeWitt cone on
three-manifolds. Zenodo. doi:10.5281/zenodo.25017122.

{[}M10{]} Thrussell, J. (2026). Degenerate and folded realizations in
Euclidean four-space: nonnegative scalar curvature and 2-convexity, the
chiral spinor Weitzenböck identity, 1-jet fold-seam recovery, and the
\(A_{2m-1}\) fold-birth hierarchy. Zenodo. doi:10.5281/zenodo.25017126.

\end{document}